\documentclass[11pt,letterpaper,onecolumn]{article}
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1.08in,headheight=14pt,headsep=16pt,footskip=30pt]{geometry}
\usepackage{xcolor,fancyhdr,tikz}
\definecolor{ink}{HTML}{164B5B}
\usepackage[colorlinks=true,allcolors=ink,bookmarksopen=true]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\lead}[1]{\textbf{#1.}\enspace}
\newcommand{\refurl}[2]{\href{#1}{#2}}
\newcommand{\R}{\mathbb{R}}

\hypersetup{pdftitle={Four Results on Proof Systems for Subset Sum Beyond the Symmetric Case},pdfauthor={Dimche Kostadinov},pdfkeywords={Subset Sum, sum of squares, proof complexity, knapsack, pseudoexpectations, branching proofs}}
\ifdefined\pdfglyphtounicode
\pdfglyphtounicode{bracehtipdownleft}{23DF}
\pdfglyphtounicode{bracehtipdownright}{200B}
\pdfglyphtounicode{bracehtipupleft}{200B}
\pdfglyphtounicode{bracehtipupright}{200B}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{radicalbig}{221A}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrightbt}{23A0}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{bracerightBig}{007D}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{floorleftbig}{230A}
\pdfglyphtounicode{floorrightbig}{230B}
\pdfglyphtounicode{floorleftBig}{230A}
\pdfglyphtounicode{floorrightBig}{230B}
\pdfglyphtounicode{floorleftbigg}{230A}
\pdfglyphtounicode{floorrightbigg}{230B}
\pdfglyphtounicode{floorleftBigg}{230A}
\pdfglyphtounicode{floorrightBigg}{230B}
\pdfglyphtounicode{ceilingleftbig}{2308}
\pdfglyphtounicode{ceilingrightbig}{2309}
\pdfglyphtounicode{ceilingleftBig}{2308}
\pdfglyphtounicode{ceilingrightBig}{2309}
\pdfglyphtounicode{ceilingleftbigg}{2308}
\pdfglyphtounicode{ceilingrightbigg}{2309}
\pdfglyphtounicode{ceilingleftBigg}{2308}
\pdfglyphtounicode{ceilingrightBigg}{2309}
\pdfglyphtounicode{angbracketleftbig}{27E8}
\pdfglyphtounicode{angbracketrightbig}{27E9}
\pdfglyphtounicode{angbracketleftBig}{27E8}
\pdfglyphtounicode{angbracketrightBig}{27E9}
\pdfglyphtounicode{angbracketleftbigg}{27E8}
\pdfglyphtounicode{angbracketrightbigg}{27E9}
\pdfglyphtounicode{angbracketleftBigg}{27E8}
\pdfglyphtounicode{angbracketrightBigg}{27E9}
\fi
\newcommand{\Cst}{36\cdot 2^{84}}

\newcommand{\norm}[1]{\lVert#1\rVert}

\newcommand{\prob}{\mathbb P}

\newcommand{\ZZ}{\mathbb Z}
\newcommand{\cH}{\mathcal H}
\newcommand{\cP}{\mathcal P}
\newcommand{\cS}{\mathcal S}
\newcommand{\cA}{\mathcal A_3}
\newcommand{\cX}{\mathcal X}

\newcommand{\one}{\mathbf{1}}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Four Results on Proof Systems for Subset Sum\\[3pt] Beyond the Symmetric Case\par}
\vspace{7pt}
{\large Two weights, stable families, random midpoints, and sparse branching\par}
\vspace{11pt}
{\large Dimche Kostadinov}\footnote{Independent researcher, Zurich, Switzerland. This work was done in a private capacity. Appendix~\ref{app:status} states what has been checked, by whom and how, and describes the use of AI tools.}\\[3pt]
{\small December 2026}
\end{center}
\vspace{4pt}

\begin{abstract}
\noindent The classical lower bound for sum-of-squares refutations of an infeasible equation \(\sum_iw_ix_i=T\) over bits concerns equal weights, where symmetry does the work. This paper collects four results that leave that case in four directions: the smallest step away from symmetry, robustness under perturbation, random weights, and a stronger proof system.
\begin{enumerate}
\setlength{\itemsep}{2pt}
\item[\textbf{I.}] \emph{Two weights.} For \(h\) coefficients equal to \(u\ge1\) and \(m\) equal to one, the least even refutation degree is characterized by strict inequalities in \(h,m,u\) and the target. Every surviving order has a witness obtained by fixing some heavy variables. At a missing midpoint this gives the exact degree, and a univariate moment test settles the remaining odd budget in general.
\item[\textbf{II.}] \emph{Stable families.} There are open sets of positive equations on \(N\) bits with all subset sums distinct and refutation degree \(\Omega(N)\). A transfer theorem extends any pseudoexpectation over a block of new variables whose weights may be perturbed independently.
\item[\textbf{III.}] \emph{Random weights.} For \(n\) random \(n\)-bit weights conditioned on having no balanced partition, the first refuting order divided by \(n\) lies between \(1-1/\sqrt2\) and \((4+\sqrt2)/14\) with high probability, while a single integer split refutes the instance with probability only \((2+o(1))n/3^n\).
\item[\textbf{IV.}] \emph{Branching with sum-of-squares leaves.} A branching proof whose questions involve at most \(w\) coordinates and whose leaves are refutations of degree \(2d\) has at least \(2^{\lfloor(Q-d)/w\rfloor}\) leaves if the root has a pseudoexpectation of order \(Q\). This applies to an explicit positive equality with \(Q\) linear in the number of variables, in every digit order.
\end{enumerate}
The parts can be read independently. Section~\ref{sec:guide} is a reading guide. Appendix~\ref{app:status} states exactly what has been checked by computation and in the Lean proof assistant, and what has not.
\end{abstract}

\setcounter{tocdepth}{1}
{\small\setlength{\parskip}{0pt}\tableofcontents}

\clearpage
\section{Overview and reading guide}\label{sec:guide}

\subsection{The setting}
Fix weights \(w_1,\ldots,w_n\) and a target \(T\) that is not a subset sum, and put \(g(x)=\sum_iw_ix_i-T\). A \emph{sum-of-squares refutation of degree \(d\)} is an identity
\[
  -1=\sum_i p_i(x)^2+g(x)\,v(x)\qquad\text{valid for all }x\in\{0,1\}^n,
\]
with \(\deg p_i\le\lfloor d/2\rfloor\) and \(\deg v\le d-1\). The degree \(D\) of the instance is the least such \(d\). By duality there is no refutation of degree \(2q\) exactly when there is a \emph{pseudoexpectation of order \(q\)}: a linear functional on polynomials of degree at most \(2q\) with mass one that is nonnegative on squares and vanishes on the permitted multiples of \(g\). We then say that order \(q\) \emph{survives}.

For equal weights and a half-integer target near \(n/2\), Grigoriev~\cite{G} proved that the degree is about \(n\). The proof, and later ones~\cite{LP,Pot}, rest on the symmetry of the equation under all permutations of the variables. Two companion papers study what determines the degree for general weights~\cite{K1,K2}. The present paper asks how far the classical picture extends once symmetry is given up, and what happens when the proof system is strengthened.

\subsection{Four directions away from the symmetric case}

\begin{center}
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}p{0.75cm}p{3.5cm}p{5.6cm}p{4.1cm}@{}}
\toprule
Part & Direction & Result & What it shows\\
\midrule
I & Two different weights instead of one & The least even degree is given by a finite test on \((h,m,u,T)\); exact degree at a missing midpoint & The symmetric theory has an exact two-class extension\\
II & Arbitrary small perturbations & Open sets of equations with distinct subset sums and degree \(\Omega(N)\) & High degree does not need coincidences among the sums\\
III & Random weights & \(q_*/n\in(0.2929,0.3868)\) with high probability; one split succeeds with probability \(\sim2n/3^n\) & High degree is typical, and one integer split almost never helps\\
IV & A stronger proof system & At least \(2^{\lfloor(Q-d)/w\rfloor}\) leaves for branching on \(w\) coordinates with degree-\(2d\) leaves & Combining branching with sum of squares does not help while questions are short\\
\bottomrule
\end{tabular}
\end{center}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\small,
  box/.style={draw=ink,rounded corners=3pt,align=center,inner sep=5pt,text width=4.3cm,fill=ink!5},
  mid/.style={draw=black!60,rounded corners=3pt,align=center,inner sep=6pt,text width=3.5cm,fill=black!4},
  arr/.style={->,black!60}]
\node[mid] (m) at (0,0) {\textbf{Equal weights}\\ degree about \(n\),\\ by symmetry};
\node[box] (a) at (-5.3,1.85) {\textbf{Part I}\\ two weights:\\ an exact criterion};
\node[box] (b) at (5.3,1.85) {\textbf{Part II}\\ open sets:\\ degree \(\Omega(N)\), distinct sums};
\node[box] (c) at (5.3,-1.85) {\textbf{Part III}\\ random weights:\\ degree linear, splits useless};
\node[box] (d) at (-5.3,-1.85) {\textbf{Part IV}\\ branching plus squares:\\ exponentially many leaves};
\draw[arr] (m) -- (a); \draw[arr] (m) -- (b); \draw[arr] (m) -- (c); \draw[arr] (m) -- (d);
\end{tikzpicture}
\caption{Four directions away from the symmetric lower bound. Parts~I and~III use the outer-layer lemma of~\cite{K2} and reprove the form they need. No part depends on another.}
\label{fig:map}
\end{figure}

\subsection{The ideas, in the order in which they appear}

\lead{Fixing heavy variables is enough (Part I)} With two weights the equation is symmetric within each class only. Part~I shows that the least even degree is still given by a simple test. For each way of fixing some heavy variables to one and some to zero, compare the two distances from the residual target to the ends of the residual range with the sums of the largest remaining weights. Order \(q\) survives exactly when some such restriction passes. Sufficiency is the outer-layer lemma. Necessity is the new part: any pseudoexpectation confines the number of selected heavy variables to a short interval, and testing the two endpoints of that interval yields the restriction. At a midpoint the test becomes a three-line table and gives the exact degree. Away from the midpoint the degree can be odd, and a criterion in the moments of one variable decides it.

\lead{Extend a functional over a block (Part II)} Lower bounds proved by symmetry are fragile: they are stated for special coefficients. Part~II gives a way to make them robust. Given any pseudoexpectation for an equation, add a block of new bits whose required count depends affinely on the old bits. The functional extends to the larger equation, and it continues to extend when every weight in the block is perturbed independently by a small amount. No lower bound on the eigenvalues of the original moment matrix is needed. Starting from a known hard system packed into one equation, this yields open sets of equations with degree linear in \(N\), which can be chosen with all subset sums distinct.

\lead{Two proof methods on one random instance (Part III)} For random weights with no balanced partition, Part~III compares two certificates of that fact. The sum-of-squares order is linear in \(n\): a lower bound comes from the largest weights, and an upper bound from representing one functional by two signed measures that vanish near opposite corners of the cube. An integer split, in contrast, can eliminate the whole real relaxation in one step, and the question is how often. The answer is a probability of order \(n/3^n\), and almost all successes come from one arithmetic pattern: exactly one weight is not divisible by three.

\lead{Short questions cannot use up the order (Part IV)} A proof system may branch on integer threshold questions and finish each branch by a sum-of-squares refutation. One question that reads all variables can defeat any order. Part~IV shows that questions on few variables cannot. Conditioning a pseudoexpectation on an answer costs \(w\) degrees of order when both answers have positive mass, and costs nothing otherwise. Following the lighter branch at each step reaches a leaf whose functional still has order larger than the degree available there. The bound is applied to one positive equality obtained by packing random clauses, simultaneously for every order of the digits.

\subsection{How to read this paper}
Each part begins with a box that states its result in a few sentences, and then its own introduction. Each part fixes its own notation; the numbering of sections, theorems and equations runs through the whole paper.
\begin{itemize}
\setlength{\itemsep}{2pt}
\item Part~I is self-contained and is the most detailed. Its even-degree theorem occupies the first four sections.
\item Part~II has one main theorem with a short proof for equal added weights and a longer perturbation argument.
\item Part~III has two independent halves, one on the sum-of-squares order and one on the integer split.
\item Part~IV is the shortest; the proof of its main theorem is brief and elementary.
\end{itemize}
The last paragraphs of each part state what the accompanying Lean development proves about it. Appendix~\ref{app:checks} lists the computations, and Appendix~\ref{app:status} gives the verification status of the whole paper.

\subsection{What is not claimed}
These are statements about specific proof systems. They are not lower bounds for algorithms. In Part~I the even-degree criterion is complete, the exact degree is given at missing midpoints, and elsewhere the odd budget is decided by a finite moment test, not by a closed formula. In Part~II the linear degree is inherited from a hard source system: the written proof uses a published lower bound for perfect matching and the Lean proof uses a clause system with a very large constant; the radius of the open sets is a sufficient bound and is extremely small. In Part~III the two bounds on the order do not meet and the existence of a limit is open; the statement on splits concerns a single split of the unlifted slice. In Part~IV the tree has no shared subproofs, the questions have bounded support, and the constant in \(Q=\lfloor n/(36\cdot2^{84})\rfloor\) makes the bound meaningful only asymptotically. The results have not been refereed. No claim of priority is made beyond what each part states about related work.

\clearpage
\part{Exact Degree for Two Weights}\label{part:two}

\noindent\fcolorbox{ink!45}{ink!4}{\parbox{\dimexpr\textwidth-2\fboxsep-2\fboxrule}{\small\setlength{\parskip}{4pt}\textbf{Part I in brief.} Consider a Boolean equation with $h$ coefficients equal to $u\ge1$ and $m$ equal to one. We characterize the least even degree of a static real sum-of-squares refutation by strict inequalities involving only the two counts, the target and the weight ratio. At every surviving order there is a certificate obtained by pinning only heavy variables and comparing the two residual target distances with the largest remaining weights. The converse is proved by confining the heavy count to a short interval and testing both of its endpoints. A sign-change argument handles the case of few unit weights. At a missing midpoint the formula gives the exact degree. Away from the midpoint we give a univariate moment criterion that also resolves the intermediate odd budget.}}
\bigskip

\section{When is a restriction sufficient?}

Consider the equation
\[
                 g=uX+Y-t=0,\qquad
             X=\sum_{i=1}^{h}x_i,\quad Y=\sum_{j=1}^{m}y_j
\]
on Boolean variables. Assume $h,m\ge1$, $u\ge1$ and $t\in\R$. Scaling covers every pair of positive weights. A target is \emph{missing} if no integers $0\le i\le h$, $0\le j\le m$ have $ui+j=t$. A static sum-of-squares refutation at budget $d$ is an identity of functions on the cube
\begin{equation}\label{A:eq:ref}
          -1=\sum_i p_i^2+gv,\qquad
          \deg p_i\le\lfloor d/2\rfloor,\quad\deg v\le d-1.
\end{equation}
Degrees are multilinear. Write $D$ for the least budget, with $D=\infty$ at an attained target. On a missing target $D$ is finite by interpolation of $-1/g$. Put $E=2\lceil D/2\rceil$. We say order $q$ \emph{survives} when $D>2q$.

The unit case is a classical symmetric obstruction~\cite{G,LP,Pot}. With two weights the symmetry group has two orbits on coordinates. Symmetry reduction of semidefinite problems~\cite{GaP} and harmonic analysis on slices~\cite{FM} suggest working with moments of the counts. The factors used in Section~\ref{A:sec:odd} are the two-class counterpart of Blekherman's symmetric square decomposition~\cite[Theorem~2.4 and Appendix~B of the full version]{LP}. Our main question is whether a much smaller family of witnesses already captures every surviving even order.

\begin{theorem}\label{A:th:even}
For a missing target and integer $q\ge1$, order $q$ survives if and only if there exist integers $a,l\ge0$ with $a+l\le h$ such that, writing
\[
        t'=t-lu,\qquad W'=au+m,\qquad b_j=\min(a,j)u+\max(0,j-a),
\]
one has
\begin{equation}\label{A:eq:test}
 a+m\ge2q,\qquad
 \min(t',W'-t')>b_{q-1},\qquad
 \max(t',W'-t')>b_q.
\end{equation}
The first failing $q$ gives $E=2q$.
\end{theorem}

The parameters fix $l$ heavy bits to one and $h-l-a$ to zero, leaving $a$ heavy bits and all the light bits free. Thus a successful test yields a specific restriction. Necessity asserts that some such restriction exists whenever \emph{any} order-$q$ functional exists. This assertion is about the attainable order and leaves open the form of other optimal functionals.

For example, take $h=3$, $m=7$ and $u=5/2$ at half the total. The three heaviest coefficients sum to $15/2$, exceeding the target $29/4$. Fix one heavy bit each way. The residual target is $19/4$ and the three heaviest remaining coefficients sum to $9/2$. Order three survives. The midpoint criterion below gives $D=8$.

For each $a$ satisfying the length bound, it suffices to ask whether $t-lu$ lies in one of the intervals
\[
                      (b_q,W'-b_{q-1}),\quad (b_{q-1},W'-b_q)
\]
for an allowed integer $l$. For $(L,R)$ the smallest candidate is $\max(0,\lfloor(t-R)/u\rfloor+1)$. Check its upper bound and both strict endpoints. For rational data this uses $O(h+1)$ arithmetic operations with floors per order. Monotonicity in the budget allows binary search. These costs concern the degree of~\eqref{A:eq:ref}. Section~\ref{A:sec:odd} treats odd degrees separately.

\section{Functionals, restrictions and the boundary length}

Write $V_j$ for functions of degree through $j$, with $V_{-1}=0$. Survival at a budget $d$ means there is a linear functional $L$ on $V_d$ with
\[
         L(1)=1,\qquad L(p^2)\ge0\quad (p\in V_{\lfloor d/2\rfloor}),
           \qquad L(gv)=0\quad(v\in V_{d-1}).
\]
Indeed, in the quotient by $gV_{d-1}$, $1$ lies in the relative interior of the square cone. The identity Gram matrix in the basis of spin characters through degree $\lfloor d/2\rfloor$ maps to a positive multiple of $1$. If $-1$ is outside the cone, separation from its relative interior in its span gives a nonzero functional nonnegative on the cone and positive at $1$. Extend it to the quotient and normalize. If the span is zero, $-1$ already vanishes in the quotient. This argument also works in odd degree.

\begin{lemma}[Outer layers, {\cite{K2}}]\label{A:lem:layer}
For $N\ge2q+1$ positive weights of total $W$, let $b_j$ sum the largest $j$. The condition $b_q<t<W-b_{q-1}$ implies survival at order $q$.
\end{lemma}
\begin{proof}
Here is the needed form of the argument of~\cite{K2}. Let $Z$ be Hamming weight, $\chi=(-1)^Z$, $\beta=N-q$, $C=\{q<Z\le\beta\}$, and $H=\prod_{j=q+1}^{\beta}(Z-j)$. With $g$ the weighted sum minus $t$, define
\[
                     F(f)=\sum_{x\notin C}\chi(x) H(x) f(x)/g(x).
\]
All denominators have the prescribed strict signs. Alternating summation kills $F(gv)$ through $\deg v\le2q-1$ since $\deg Hv\le N-1$.

A function of degree at most $N-q-1$ vanishing on $C$ belongs to $HV_{q-1}$. Indeed restriction onto $C$ is surjective, since for $A\in C$ the polynomial
$\prod_{i\notin A}(1-x_i)\prod_{j=q+1}^{|A|-1}(Z-j)$ isolates $A$ there. The kernel has dimension $\sum_{j=0}^{q-1}\binom Nj$ by binomial symmetry. Multiplication by $H$ on $V_{q-1}$ is injective by interpolation on the lowest $q$ layers and supplies the entire kernel.

If $p\in V_q$ pairs to zero against $V_q$ under $F$, extend $Hp/g$ by zero on $C$. It has degree at most $N-q-1$ because $V_q^\perp=V_{N-q-1}$ under alternating summation, by monomial cancellation and dimension. Thus it equals $Hv$ for $v\in V_{q-1}$. The identity $p=gv$ holds on all layers through $q$ and hence everywhere by triangular interpolation. Conversely these products are radical vectors. The form has constant rank $\binom Nq$ on the straight path from $g$ to $Z-\beta$, since the signs off $C$ remain strict. Its inertia is constant by continuity.

At the endpoint put $P=H/(Z-\beta)$. The full alternating sum of $Pf^2$ vanishes for $f\in V_q$, so the omitted layer gives $(-1)^{\beta+1}F(f^2)=P(\beta)\sum_{Z=\beta}f^2$. This fixes the positive orientation along the path. Its value on $1$ cannot be zero, since then Cauchy--Schwarz and idempotence give zero norm for every monomial through $q$, contradicting positive rank. Normalize this oriented functional.
\end{proof}

\lead{Homogeneous coordinates}
Using spins $s_i=2x_i-1$, append a reference spin $s_0$ of weight $c=|W-2t|$ when $c>0$. After possibly reversing all original spins, the homogeneous linear equation $G=0$ in these spins restricts at $s_0=1$ to twice the original equation, up to sign. At even budget $2q$ a refutation restricts to this chart. Conversely lift a chart root $p$ to $s_0^{q\bmod 2}p((s_0s_i)_i)$ and the multiplier to $s_0v((s_0s_i)_i)$, absorbing the constant scale. In each case the highest possible terms have no extra spin after reduction, so the degree bounds hold. A functional lifts by averaging the two charts, obtained from one another by global spin reversal.

\begin{proof}[Sufficiency in Theorem~\ref{A:th:even}]
If $a+m\ge2q+1$, complement if necessary to put the larger residual distance on the target side and apply Lemma~\ref{A:lem:layer}. If $a+m=2q$, the two distances are unequal since $b_q\ge W'/2$. Append their absolute difference $c$. The largest $q$ entries of the augmented list sum to $\max(b_q,c+b_{q-1})$, strictly less than the new half-total by~\eqref{A:eq:test}. Apply the lemma to this homogeneous problem and pass to the chart. Substitution of the fixed bits in any parent refutation would refute the residual equation with the same budget.
\end{proof}

\section{The heavy count has short support}

Assume an order-$q$ functional exists and the original list fails~\eqref{A:eq:test} with $a=h,l=0$. We have $h+m\ge2q$, since otherwise $-1/g$ is a multiplier of degree at most $2q-1$. Average $L$ over permutations within the two classes. Write $(z)_k=z(z-1)\cdots(z-k+1)$, with $(z)_0=1$.

\begin{lemma}\label{A:lem:measure}
After possibly complementing all bits there are $k\le q$ and a probability vector $(\lambda_i)_{0\le i<k}$ such that
\[
              L(f(X))=\sum_{i=0}^{k-1}\lambda_i f(i)
                 \qquad(\deg f\le2q).
\]
\end{lemma}
\begin{proof}
For $h<q$ take $k=h+1$. Then $(X)_k$ vanishes identically. For $h\ge q$, set $W=hu+m$ and orient $t\le W-t$. The single-bit expectations lie in $[0,1]$ by positivity, so $0\le t\le W$. Equality of either side with $(q-1)u$ or $qu$ would give an attained target.

If $t<(q-1)u$, take $k=q-1$. This case requires $q\ge2$. For the inclusion indicator $I$ of any $k$ heavy bits, the equation gives $0=L(Ig)\ge(ku-t)L(I)$ since all remaining terms are nonnegative multiples of indicators on at most $q$ bits. Hence $L(I)=0$.

Otherwise failure of the unrestricted test gives $t\le W-t<qu$. Take $k=q$ and lift to the homogeneous chart. The $q$ spins of any chosen heavy set $C$ have weight $A=qu$, greater than the remaining augmented weight $R$ because the augmented half-total is $W-t$. Let $I$ indicate agreement of all spins of $C$ and choose $p\in C$. Then
\[
       s_p I G=(A-R)I+\sum_{j\notin C}w_j I(1+s_ps_j).
\]
The multiplier $s_p I$ depends on $q$ spins. Each term $I(1+s_ps_j)$ is twice an agreement indicator on $q+1$ spins. Such an indicator has only even monomials. If its top degree is $q+1$, multiply it by one spin in that set to get a root of degree at most $q$ with the same square. Thus all expectations on the right are nonnegative, and $L(I)=0$ in the lifted functional. Agreement is invariant under simultaneous reversal, so this zero descends to the original chart. Each of the two orientations has nonnegative mass and therefore zero mass.

In either zero-mass case an inclusion indicator on $k$ heavy bits kills every monomial multiple through total degree $2q$. First refine it by at most $q-k$ further literals. Each refinement has zero mass, as the masses are nonnegative and add to zero. Its norm is zero by idempotence. Split off any remaining at most $q$ variables and use Cauchy--Schwarz. Summing over ordered distinct indices gives $L((X)_k f(X))=0$ through $\deg f\le2q-k$. The same identity holds for $h<q$ by construction. Divide by $(X)_k$ and interpolate the remainder at $0,\ldots,k-1$. Each Lagrange polynomial has degree at most $q-1$ and agrees with its square on this grid, proving that its mass is nonnegative. The masses sum to one.
\end{proof}

\section{The endpoint tests}

Let $l,r$ be the first and last indices of positive mass in Lemma~\ref{A:lem:measure}. Put $a=r-l\le q-1$ and
\[
        y_i=t-ui,\qquad x=y_r,\quad z=m-y_l,\qquad m=x+au+z .
\]
Here $x,z$ are scalar distances. On polynomials in $(X,Y)$ of degree through $2q$, division by $g$ permits substitution of $Y=t-uX$. Their expectations are thus averages at $(i,y_i)$ with masses $\lambda_i$. The permutation average of an inclusion on $j$ distinct light bits is $(Y)_j/(m)_j$, and that of an exclusion is $(m-Y)_j/(m)_j$.

\begin{lemma}\label{A:lem:end}
The endpoints satisfy $\min(x,z)>q-a-1$ and $\max(x,z)>q-a$.
\end{lemma}
\begin{proof}
To see $x\ge0$, multiply a light literal by the degree-$a$ interpolation polynomial isolating $r$ on $l,\ldots,r$ and take the square. Its expectation is $\lambda_r x/m$. Exclusion at $l$ gives $z\ge0$. Thus $0\le y_i\le m$ throughout the interval. Each $y_i$ is nonintegral because the target is missing.

Write $b=q-a$. If $x<b-1$, then $j=\lfloor x\rfloor+2\le b$. When $j\le m$, the same isolator times $j$ light inclusions is a permitted root. Its square has negative expectation since $(x)_j<0$. If $j>m$, multiply the identity $(Y)_{m+1}=0$ by the isolator. Its degree is at most $a+j\le q$, while its evaluation at the isolated endpoint is nonzero. The exclusion argument proves the same bound for $z$.

It remains to rule out $x,z\in(b-1,b)$. There are two cases.

\lead{At least $2q$ light bits}
Here $a\ge1$, since otherwise $m=x+z<2q$. Take $j=b+1\le q$ disjoint pairs of light bits and multiply their differences. Counting the orientations in which the product is nonzero shows that the permutation average of its square is
\[
                      \frac{2^j(Y)_j(m-Y)_j}{(m)_{2j}} .
\]
Multiply the root by $\prod_{l<i<r}(X-i)$. Its total degree is $j+a-1=q$. Only the endpoints contribute. At either endpoint the smaller argument $x$ or $z$ makes its falling factorial negative, while the other argument exceeds $q$ since $m\ge2q$. This contradicts positivity.

\lead{Fewer than $2q$ light bits}
Set $P(Y)=(Y)_{m+1}$. Since it vanishes on all light assignments,
\[
             \sum_i \lambda_i P(y_i) f(i)=0
                         \qquad(\deg f\le2q-m-1).
\]
Thus the nonzero values $P(y_i)$ on the positive support must change sign at least $2q-m$ times. Otherwise put one root of $f$ strictly between each successive opposite-sign pair in that support and choose its overall sign to make the sum positive.

On the full interval $l,\ldots,r$, a sign change occurs exactly at an odd drop of $\lfloor y_i\rfloor$. The total drop equals $D_0=m-2b+1$. If $1\le u<2$, each drop is one or two. There are $2a-D_0=2q-m-1$ odd drops. If $u\ge2$, each is at least two and $D_0\le2a$, forcing every drop to equal two. Passing to a subsequence cannot increase sign changes. Both cases contradict the required number.
\end{proof}

\begin{proof}[Necessity in Theorem~\ref{A:th:even}]
Retain $a=r-l$ heavy bits and pin $l$ heavy bits to one. The two residual distances are $au+x$ and $au+z$. Lemma~\ref{A:lem:end} gives exactly the two strict comparisons in~\eqref{A:eq:test}. Also $m+a=x+z+a(u+1)>2q-1$, so the integral length suffices. Undo the complementation of the pins if used.
\end{proof}

\section{The midpoint and an odd-degree example}

\begin{corollary}\label{A:cor:mid}
At a missing midpoint $t=(hu+m)/2$, $D=E$. Order $q$ survives precisely when one or more applicable inequalities hold in the following table.
\[
\begin{array}{ll}
 \text{all }h & 2\big(\min(q,h)u+\max(0,q-h)\big)<hu+m,\\
 h\text{ even} & m>2q,\\
 h\text{ odd} & u<m-2q+2 .
\end{array}
\]
\end{corollary}
\begin{proof}
The equation is homogeneous in spins. Averaging an odd-budget refutation with its global reversal preserves the root budget and keeps only the odd part of the multiplier. This reduces the budget by one. The three lines suffice by retaining all heavy bits, balancing equal numbers pinned each way, or balancing all but one and retaining that one, respectively. In the last case $u\ge1$ ensures $m\ge2q$.

If the first line fails but the order survives, the endpoint argument supplies $a<q$. Let $j$ be the absolute difference between the counts pinned each way, so $j\equiv h-a\pmod2$. The difference of the two residual distances is $ju$, and the conditions become
\[
           m-2q+2>(u-2)a+ju,\qquad m-2q>(u-2)a-ju .
\]
Failure of the first line implies $m-2q\le(u-2)\min(h,q)$ (use $h\ge q$ and $hu\ge qu$ when $h\ge q$). For $u<2$, $j=0$ contradicts the second inequality. If $j\ge1$, then $\min(h,q)-a\ge1$, and $(2-u)(\min(h,q)-a)+ju\ge2$ contradicts the first. For $u\ge2$, $j=0$ gives $m>2q$ and, when $h$ is odd, $a\ge1$ gives $m-2q>u-2$. For $j\ge1$ the first inequality alone gives $m-2q>u-2\ge0$.
\end{proof}

\lead{Checking the table directly}
Given a proposed pinning $(a,l)$, put $j=|h-a-2l|$. The two doubled distances, in increasing order, are $m+au-ju$ and $m+au+ju$. This formula keeps the strict endpoints even when $j=0$. The Lean theorem \texttt{ElevenMid.pinned} proves that the finite test in~\eqref{A:eq:test} at the midpoint is equivalent to the three lines of the table. The arithmetic equivalence does not require the missing-target assumption. That hypothesis enters when using Theorem~\ref{A:th:even} to interpret the test as a statement about degree.

\lead{An odd first degree}
Take two weights $17$, six weights $10$ and target $33$. In units of ten we have $u=1.7$, $t=3.3$. The three possible residual light counts are $3.3,1.6,-0.1$, so this target is missing. At $q=3$ choose $a=1,l=0$ in~\eqref{A:eq:test}. The distances $3.3,4.4$ exceed $b_2=2.7,b_3=3.7$ respectively, hence $D>6$. If budget seven survived, the distribution of $X$ on $0,1,2$ would have nonnegative masses, since its three isolating indicators have degree two. But
\[
               0=L((Y)_7)=L((3.3-1.7X)_7)<0
\]
because all three falling factorials are strictly negative. Thus $D=7$ and $E=8$. An explicit refutation gives the same upper bound using just one square.

Put $a=33/10-(17/10)X$, $F(z)=\prod_{i=0}^6(z-i)$ and let $V(Y,a)$ be the polynomial divided difference defined by $F(Y)-F(a)=(Y-a)V(Y,a)$. The three values of $F(a)$ are all less than $-1$. Define $p$ on the two heavy bits by $p=\sqrt{-1-F(a)}$. Its multilinear representative has degree at most two. Since $F(Y)=0$ at every possible light count, we obtain
\[
              -1=p^2-(Y-a)V(Y,a).
\]
The multiplier has total degree at most six. This certificate illustrates why the odd budget must be tested separately.

\section{An exact univariate test for the remaining budget}\label{A:sec:odd}

\lead{Why averaging a functional still requires every square}
Consider a separate example on the layer of four selected bits among five heavy and five light positions, of weights two and one. The score is $4+X$. At target $9/2$, put $z=1/2$. Define a signed functional by averaging on each level $X=j$, $0\le j\le4$, and combining the five averages with interpolation weights
\[
 \lambda_j=\prod_{\substack{0\le a\le4\\a\ne j}}\frac{z-a}{j-a}.
\]
On polynomials in $X$ of degree at most four this is evaluation at $z$. Every invariant square with root degree at most two therefore has nonnegative value. Yet for two distinct heavy bits the square of $x_1x_2$ reduces to $x_1x_2$, and its value is
\[
    \sum_{j=0}^4 \lambda_j\frac{j(j-1)}{5\cdot4}
      =\frac{z(z-1)}{20}=-\frac1{80}.
\]
Thus the invariant tests alone miss a negative diagonal entry of the full moment matrix. The extra layer condition is used only in this example. The criterion below concerns the original single equation.

Only $d=E-1$ needs to be checked once $E$ is known. We state the moment criterion for every $d\ge0$. Write $s=\lfloor d/2\rfloor$ and $y=t-uX$ as a univariate polynomial.

\begin{theorem}\label{A:th:odd}
Budget $d$ survives if and only if a linear functional $\ell$ on univariate polynomials of degree at most $d$ satisfies $\ell(1)=1$,
\begin{equation}\label{A:eq:grid}
 \ell((X)_{h+1}X^r)=0,\qquad\ell((y)_{m+1}X^r)=0
\end{equation}
for each $r\ge0$ within the respective degree limits, and the following matrices are positive semidefinite. For $2i\le h$, $2j\le m$, $i+j\le s$, $i,j\ge0$, put
\[
 H_{ij}=(X)_i(h-X)_i(y)_j(m-y)_j,\qquad
 e=\min(s-i-j,h-2i,m-2j).
\]
The required matrix is
\begin{equation}\label{A:eq:gram}
                    \left[\ell(H_{ij}X^{b+c})\right]_{0\le b,c\le e}.
\end{equation}
\end{theorem}

\begin{proof}
\textit{Necessity without symmetrizing.}
Let $F$ be any surviving Boolean functional, and define $\ell(p)=F(p(X))$ through degree $d$. For a polynomial $Q(X,Y)$ of total degree at most $d$, the difference $Q(X,Y)-Q(X,t-uX)$ is divisible by $g=Y-(t-uX)$ with quotient of degree at most $d-1$. Thus $F$ gives the same value to both expressions. The two count grids vanish on actual bits and yield~\eqref{A:eq:grid}.

For a class $A$ of $n$ bits with count $Z$, put $B_i(A)=(Z)_i(n-Z)_i$. For $i\ge1$ one has the Boolean identity
\[
 B_i(A)=\frac12\sum_{\substack{a,b\in A\\a\ne b}}
        (x_a-x_b)^2 B_{i-1}(A\setminus\{a,b\}).
\]
Exactly $2Z(n-Z)$ ordered pairs disagree. Each surviving pair removes one bit of each value. Iteration from $B_0=1$ expresses $B_i$ as a positive sum of squares of roots of degree at most $i$. Apply this independently to the heavy and light classes. Multiplication by $p(X)^2$, with $\deg p\le s-i-j$, gives roots of degree at most $s$. After the substitution above this yields $\ell(H_{ij}p^2)\ge0$, in particular~\eqref{A:eq:gram}. This direction uses no assumption of symmetry on $F$.

\textit{Sufficiency.}
Average a Boolean polynomial on each pair of count layers. A monomial using $b$ heavy and $c$ light coordinates averages to $(X)_b(Y)_c/((h)_b(m)_c)$. Define the functional by taking that average, substituting $Y=y$ and applying $\ell$. The construction is independent of the representative: any polynomial vanishing on the rectangular count grid is a sum of multiples of $(X)_{h+1}$ and $(Y)_{m+1}$ within its degree budget. Here is a direct proof after substitution. Write the difference as $\sum_\nu p_\nu(X)q_\nu(Y)$ with each degree sum at most $d$. Replace $p_\nu$ by its remainder modulo $(X)_{h+1}$. No degree increases, and the first grid relation kills the change. For any fixed $b=0,\ldots,m$, the new polynomial at $Y=b$ has degree at most $h$ in $X$ and vanishes at all $h+1$ heavy counts. It therefore vanishes identically. In particular the substituted polynomial vanishes at every $X=(t-b)/u$. These points are distinct, so $(y)_{m+1}$ divides it. The second grid relation kills it, since its degree is at most $d$. This argument also covers the case in which one grid polynomial has degree greater than $d$. Averaging commutes with multiplication by $g$, so all equation tests hold.

To describe squares, consider first one class of $n$ bits with count $Z$. At level $i$ let $U$ raise an array on $i$-sets by summing over the immediate subsets of each $(i+1)$-set. Write $D_-$ for the adjoint lowering operator. A harmonic array has $D_- f=0$, and represents $\sum_{|A|=i}f_A x_A$. Each level is the orthogonal sum of the raising image and the harmonic space. Counting deletions and insertions gives
\[
           D_-U-UD_-=(n-2i)I
\]
on level $i$. Thus there are no nonzero harmonics above the middle level. Multiplication by $Z$ sends a level-$i$ polynomial to $i$ times itself plus its raising. Iterating the decomposition in both classes expresses a root through degree $s$ as products of harmonics of levels $i,j$ times polynomials in $X,Y$ of degree at most $s-i-j$, summed over the pairs of basis vectors.

More explicitly, a monomial of bidegree $(a,b)$ contributes at levels $(i,j)$ only when $i\le a$ and $j\le b$. Repeated raising contributes at most $a-i$ powers of the first count and $b-j$ powers of the second. Each nonzero term thus uses at most $a+b-i-j$ units of count degree. Above the middle, raising is onto by complementing subsets and applying the adjoint statement below the middle. This includes the central map between two equal-sized levels.

On a count layer the kernel for levels $i,k$ has entries $(Z)_{|A\cup B|}/(n)_{|A\cup B|}$. Expand it in the basis $\binom{|A\cap B|}{r}$. Each term factors through sums of coefficients over supersets of an $r$-set. Repeated lowering kills these sums for $r<i$ or $r<k$. Only $r=i=k$ survives, with a scalar multiplying the ordinary inner product. To find it, take the product of $i$ disjoint differences. This is harmonic, has squared coefficient norm $2^i$, and has mean square $2^i(Z)_i(n-Z)_i/(n)_{2i}$. The scalar is therefore $(Z)_i(n-Z)_i/(n)_{2i}$.

One can also find the scalar by mixed finite differences. Let \(M_r=(Z)_r/(n)_r\) and \(\Delta M_r=M_r-M_{r+1}\). Then for \(j+r\le n\)
\[
  (n)_{j+r}\Delta^j M_r=(Z)_r(n-Z)_j .
\]
The case \(j=0\) is the definition. For the next case subtract the two formulas at \(r,r+1\) after multiplying the first by \(n-j-r\). The surviving factor is \((n-j-r)-(Z-r)=n-Z-j\). Pairing a level-\(i\) harmonic with itself gives \(\Delta^i M_i\) times its squared coefficient norm. This computation is valid at all real \(Z\).

Using orthonormal harmonic bases and substituting $Y=y$, the averaged square is thus a sum of positive multiples of $H_{ij}p(X)^2$ with $\deg p\le s-i-j$. Every summand before substitution has total count degree at most \(2i+2j+2(s-i-j)=2s\). Equality of the layer formulas holds on the rectangle. The two representatives may differ away from that grid. Their difference is a sum of grid multiples within degree \(2s\), so the preceding division argument makes the two values agree under \(\ell\). This proves the matrix test before trimming.

Finally, $H_{ij}(X-i)_{h-2i+1}$ is divisible by $(X)_{h+1}$. Likewise $H_{ij}(y-j)_{m-2j+1}$ is divisible by $(y)_{m+1}$. The second extra factor has degree exactly $m-2j+1$ in $X$ because $u\ne0$. Put $k=s-i-j$. If $k>e$, divide $p$ by the shorter extra factor $A$, breaking ties either way. With remainder $r$ we have $\deg r\le e$ and
\[
 H_{ij}(p^2-r^2)=H_{ij}A\,\big((p-r)/A\big)(p+r).
\]
The left side has degree at most $2i+2j+2k=2s\le d$ and the right side is a multiple of the corresponding grid. Hence the two weighted squares agree under~\eqref{A:eq:grid}. The same conclusion is immediate with $r=p$ if $k=e$. Expanding $r=\sum_{b=0}^e a_b X^b$ now gives the quadratic form of~\eqref{A:eq:gram}, including the scalar case $e=0$. Conversely the trimmed roots are themselves allowed. This argument uses no inverse moment matrix.
\end{proof}

If $\max(h,m)\ge E-1$, then $D=E$. Indeed from budget $E-2$ to $E-1$ the root degree stays fixed and at most one grid contributes a new equation, with nonzero coefficient on the new top moment. More explicitly, put $d=E-1$ and extend the old functional arbitrarily through degree $d$. If a new equation $\ell(P)=0$ occurs, replace the extension on $Q$ by
\[
 \ell(Q)-\frac{\ell(P)}{[X^d]P}[X^d]Q.
\]
This kills the new equation and preserves every value below degree $d$, including each entry of the Gram matrices. With no new equation the extension already suffices. In general there are $d$ scalar moments after normalization. For rational data the test gives finite real-algebraic feasibility, without an assertion about polynomial-time exact semidefinite feasibility.

\lead{What Lean proves about Part I}
The archived result \texttt{Scope18.paper17} includes attained targets, Theorem~\ref{A:th:even} and the earlier odd-budget test on the full monomial Gram form. The declaration \texttt{RoundEight.Count.paper17} proves Theorem~\ref{A:th:odd} in both directions starting from the original Boolean refutation predicate. The formal statement allows arbitrary $d,h,m\ge0$, real $t$ and nonzero real $u$. Only this criterion uses the wider parameter range. In Lean the functional is defined on all univariate polynomials. Restrict to degrees through $d$ to get the stated version, or extend a truncated functional by zero on higher monomials. Every tested entry has degree at most $d$.

The proof uses the direct pair identity for necessity, and the signed layer extension, harmonic expansion, grid division and trimming for sufficiency. The declaration \texttt{RoundEight.Count.shortcut} gives the one-grid extension from $2q$ to $2q+1$ when $\max(h,m)\ge2q+1$. The separate midpoint table in Corollary~\ref{A:cor:mid} and the operation count use the written arguments. The files \texttt{FiveSeven.lean} and \texttt{FiveGaps.lean} check the exact example in units of ten and the negative pair test.

\clearpage
\part{Stable Lower Bounds with Distinct Subset Sums}\label{part:stable}

\noindent\fcolorbox{ink!45}{ink!4}{\parbox{\dimexpr\textwidth-2\fboxsep-2\fboxrule}{\small\setlength{\parskip}{4pt}\textbf{Part II in brief.} We construct open sets of infeasible positive Boolean equations on $N$ bits with pairwise distinct subset sums and sum-of-squares degree $\Omega(N)$. Every signed grouping of the augmented coefficients has three or fewer groups carrying more than half its absolute mass. The key step extends a given pseudoexpectation using a block whose required count depends affinely on the original bits. A perturbation estimate relative to the source seminorm allows independent changes of all block weights, even when the source moment matrix is singular.}}
\bigskip

\section{The transfer theorem}

Work on the Boolean cube over $\R$, with multilinear degree. An order-$q$ functional $L$ for $g=w^\top x-T$ is normalized by $L(1)=1$, is nonnegative on squares of degree-$q$ or lower roots, and kills $gf$ for $\deg f\le2q-1$. Its existence rules out a static refutation $-1=\sum_i p_i^2+gf$ at those budgets. The equal-weight case draws on the fractional slices studied by Grigoriev and Potechin~\cite{G,Pot}. Kothari, O'Donnell and Schramm~\cite{KOS} impose hard cardinality constraints in random constraint systems. Here the source functional is arbitrary and the conditional count can vary with every source bit.

\begin{theorem}\label{S:th:transfer}
Let $L$ have order $q\ge1$. Add $m=2k$ Boolean bits $y$ and put
\[
  (w+\delta)^\top x+\alpha b^\top y=T+\alpha k+\Delta,\qquad
  u=(\Delta-\delta^\top x)/\alpha,\quad A=\max_{x\in\{0,1\}^n}|u(x)|,\quad\alpha>0.
\]
The new equation admits an order-$q$ functional agreeing with $L$ on the original variables in either of the following cases.
\begin{enumerate}
\item All $b_i=1$, $q\le k$ and $A\le k-q+1$.
\item $m=4q$, $A\le(q+1)/2$ and
$\varepsilon=\sum_i|b_i-1|\le\rho_q=2^{-14q-6}(8q+8)^{-2q}$.
\end{enumerate}
\end{theorem}

The radius in the second case is a sufficient bound. It does not require a lower estimate on any nonzero eigenvalue of the original Gram matrix.

\section{Conditional moments for equal weights}

Write $v=k+u$, $(z)_j=z(z-1)\cdots(z-j+1)$ and $(z)_0=1$. First take $b_i=1$. Define a conditional linear map on products $f(x)y_S$ by replacing the squarefree monomial $y_S$ with
\[
               \mu_{|S|}(v),\qquad \mu_j(v)=(v)_j/(m)_j,\quad j\le 2q.
\]
Apply $L$ after replacement. Total degree does not increase. The recurrence $(m-j)\mu_{j+1}=(v-j)\mu_j$ enforces $\sum_i y_i=v$ against all allowed multipliers. The old equation remains valid, and the new residual is $g+\alpha(\sum_i y_i-v)$.

For arrays on $j$-subsets define $(D_j z)_S=\sum_{i\notin S}z_{S+i}$ on $(j-1)$-subsets, where $S+i=S\cup\{i\}$. Choose an orthonormal basis of $\ker D_j$ in coefficient space, writing its members as polynomials $h_a(y)=\sum_{|S|=j}h_{a,S}y_S$ of level $j_a=j$. Include the constant at level zero. Every degree-$q$ root is equivalent modulo $\sum_i y_i-v$ to
\[
                  \sum_a f_a(x)h_a(y),\qquad \deg f_a\le q-j_a .
\]
Indeed the complementary space $\mathrm{im}\,D_j^\top$ consists of the leading arrays in $y$ of multiples of the equation by level-$(j-1)$ forms. Subtract these and descend. Total degree stays within budget, and the difference of the two squares is an allowed equation multiple.

The conditional Gram entries are diagonal, with
\begin{equation}\label{S:eq:lambda}
     \mathcal E_x(h_a h_c)=\mathbf1_{a=c}\lambda_{j_a}(v),
       \qquad \lambda_j(v)=\frac{(v)_j(m-v)_j}{(m)_{2j}} .
\end{equation}
For levels $j,l$ the coefficient kernel at sets $S,B$ is $\mu_{j+l-|S\cap B|}$. Expand it in the functions $\binom{|S\cap B|}{i}$. Summation against either harmonic array vanishes below its level by repeated lowering. Only $i=j=l$ remains, giving a scalar times the coefficient inner product. To evaluate it, take a product of $j$ disjoint differences. Its coefficient norm squared is $2^j$. At integral $v=0,\ldots,m$ its mean square on the uniform $v$-slice is $2^j\lambda_j(v)$, by counting pair orientations. The identity extends by interpolation since $2j\le m$.

Write $u=\sum_{i\ge0}c_i s_i$ with $s_0=1$, $s_i=2x_i-1$. Then $A=\sum_i|c_i|$. For $a\ge A$,
\[
 a^2-u^2=(a^2-A^2)+
 \sum_{i<l}|c_ic_l|\big(\operatorname{sgn}(c_i)s_i-\operatorname{sgn}(c_l)s_l\big)^2 .
\]
The numerator of $\lambda_j(k+u)$ is $\prod_{i=0}^{j-1}((k-i)^2-u^2)$. Each factor is a sum of squares of affine functions by the first hypothesis. The product has roots of degree at most $j$. Multiplying by $f_a^2$ and applying $L$ proves positivity and the first assertion.

\section{Independent changes of the added weights}

Set $m=4q$ and $k=2q$. Write $b(S)=\sum_{i\in S} b_i$ and replace $D_j$ by $(D_j^b z)_S=\sum_{i\notin S}b_i z_{S+i}$. Comparing diagonal and off-diagonal entries yields
\[
       D_jD_j^\top=D_{j-1}^\top D_{j-1}+(m-2j+2)I ,
\]
where the first term is zero at $j=1$. Through $j=2q$ the least singular value on the row space is at least $\sqrt2$. Each fixed-index deletion has norm at most one, so $\norm{D_j^b-D_j}\le\varepsilon$. Thus $D_j^b$ has a right inverse $R_j$ of norm at most two. Moreover $\mathrm{im}\,(D_j^b)^\top$ remains complementary to $\ker D_j$, since projecting $(D_j^b)^\top$ onto $\mathrm{im}\,D_j^\top$ changes the original $D_j^\top$ by at most $\varepsilon$. The descending reduction above therefore uses the very same harmonic basis with equation $b^\top y=v$.

\lead{Repairing the moments}
Let $c_j$ be the constant array with entry $\mu_j(v)$. Starting at $M_0=1$, set
\[
 M_j=c_j+R_j\left(\big((v-b(S))M_{j-1}(S)\big)_{|S|=j-1}-D_j^b c_j\right).
\]
Each entry has degree at most $j$. Applying $D_j^b$ verifies the perturbed recurrence exactly. Replacing $y_S$ by $M_{|S|}(S)$ therefore preserves the source and both equation tests.

For a polynomial vector $P$ in the original spins put $\norm{P}_*=\sum_H\norm{\widehat P(H)}_2$, using multilinear Walsh coefficients. Multiplication by a scalar costs at most its coefficient $\ell_1$ norm, by convolution. Each factor $(k-t+u)/(m-t)$ for $0\le t<j$ has cost at most one. Hence $\norm{c_j}_*\le 2^{m/2}$. Put $E_j=M_j-c_j$. Subtracting the unperturbed recurrence gives
\[
 \norm{E_j}_*\le2(m+1)\norm{E_{j-1}}_*+4\varepsilon\,2^{m/2},
 \qquad E_*:=\max_{j\le2q}\norm{E_j}_*
          \le4\varepsilon\,2^{m/2}(2m+5)^{2q}.
\]
Indeed the diagonal multiplication by $v-b(S)$ costs at most $k+A+\varepsilon\le m+1$ on this vector norm. The perturbations in $b(S)$ and $D_j$ each cost at most $\varepsilon$, before applying $R_j$. The last estimate follows by iteration from $E_0=0$.

\lead{The source may be singular}
A perturbed entry of~\eqref{S:eq:lambda} differs by a polynomial of degree at most $j_a+j_c$ with Walsh coefficient sum at most $2^m E_*$, since each normalized harmonic has coefficient $\ell_1$ norm at most $2^{m/2}$. Split each Walsh monomial into disjoint parts of sizes at most $j_a,j_c$. Cauchy--Schwarz under $L$ and the identity $\chi_H^2=1$ give
\[
          |L(f_a f_c \chi_H)|\le\sqrt{L(f_a^2)L(f_c^2)} .
\]
There are at most $2^m$ harmonics. The total error in the square test is therefore at most $2^{2m}E_*\sum_a L(f_a^2)$. In particular a direction of zero source norm costs zero.

For the unperturbed test, $A\le(k-i)/2$ for $i<q$. The affine square identity gives each factor the constant lower bound $3(k-i)^2/4$ with a sum-of-squares remainder. Multiplying these certificates and using $(k)_j^2/(2k)_{2j}\ge4^{-j}$ yields a lower bound $(3/16)^q\sum_a L(f_a^2)$. Finally
\[
       2^{2m}E_*\le4\cdot2^{10q}\rho_q(8q+5)^{2q}
                  <2^{-4q-4}<(3/16)^q.
\]
This proves Theorem~\ref{S:th:transfer} in the independent case.

\section{An open family with distinct sums}

Augment the weights by $2T-\sum_i w_i$. Assign signs to the augmented entries, partition them into groups and take the absolute value of each group sum. Such a grouping includes pinning bits to a reference sign and identifying other spins up to sign. Say that the grouping exposes order $r$ if its $r$ largest lengths sum to strictly less than half the total, padding by zeros when needed. Write $h_{\rm all}$ for the largest exposed order, or zero if none is positive.

\begin{theorem}\label{S:th:sep}
For arbitrarily large $N$ there is a nonempty open set of positive $N$-weight equations with missing targets and all subset sums distinct. Throughout this set the refutation degree is $\Omega(N)$ and $h_{\rm all}\le2$. The set can be chosen to contain integer data.
\end{theorem}

\textbf{Which part depends on the source?}\enspace 
Theorem~\ref{S:th:transfer} takes a functional as input. The next proof obtains it from a graph using the matching lower bound of Austrin and Risse~\cite{AR}. The archived Lean proof uses clause equations. Both give arbitrarily large open families with degree linear in the number of variables. Their source instances and constants can differ.

\begin{proof}
For any fixed signed grouping and $r$, equality in the half-total comparison would give a signed zero sum of the entire augmented list. Indeed orient each group by its sum and then reverse the groups outside the largest $r$. A signed zero sum is equivalent to a hit of the original target by orienting the reference entry. Thus the comparison is constant on connected regions of missing targets by continuity. Padding by zeros leaves the test unchanged.

Austrin and Risse~\cite[Theorem A.3 and equation (3)]{AR} give graphs of maximum degree five on arbitrarily large odd numbers $v$ of vertices whose perfect-matching equations $\sum_{e\ni i}x_e=1$ require sum-of-squares degree $\Omega(v)$. Consequently they admit an order-$q$ functional for some $q=\Theta(v)$. Indeed Boolean multilinearization of an identity can be lifted using multiples of the Boolean axioms within the same degree. In the quotient by allowed row multiples the identity Gram matrix on spin monomials gives a positive constant in the relative interior of the square cone. Separation from $-1$ and normalization then give the functional.

Number vertices from zero. Give an edge $ij$ weight $64^i+64^j$ and use target $\sum_i64^i$. There is no carrying, so a hit would give a perfect matching, impossible by parity. More precisely, each vertex digit is a selected degree between zero and five, so equality with the target forces degree one at every vertex. For the equation tests the same conclusion about the transfer follows by linearity alone. The packed residual is the sum of the vertex residuals with multipliers $64^i$. Linearity gives a functional for the packed equality. We show $h_{\rm all}\le2$ for these coefficients.

In a signed grouping take the highest place $t$ at which some group has nonzero digit coefficient, prior to taking absolute values. Such a place exists since complete cancellation would imply a hit. Let $p$ be the absolute coefficient of the group containing the reference entry and $L'$ the sum of the other absolute coefficients there. If the vertex has degree $d$ and $a$ incident edges occur in the reference group, then
\[
               p\ge |2-d|-a,\qquad L'\le d-a,\qquad L'-p\le2.
\]
Select the reference group and the two largest other digit magnitudes, or all nonzero groups at this digit if fewer suffice. With two nonzero outside groups the selected excess over the rest is at least $p+4-L'\ge2$. Otherwise it is at least one. At each lower digit the absolute mass is at most $d+|2-d|\le8$ using its local degree. The lower places can change the comparison by at most $8(64^t-1)/63<64^t$. Thus some three or fewer groups still carry strictly more than half the mass. This proves the assertion for every signed grouping.

Multiply the integer core and target by $4m+1$ with $m=4q$. Add $m$ unit bits and shift the target by $2q$. Raising the added weights and their target contribution continuously from zero to this scale preserves infeasibility, since the old residual has magnitude at least $4m+1$ and the added residual has magnitude at most $2q$. The comparison argument preserves $h_{\rm all}$. The strict room in both bounds of Theorem~\ref{S:th:transfer}(2) gives a full open neighbourhood of the padded centre with survival through $q$. Shrink it to preserve the strict comparisons and infeasibility. Delete the finitely many hyperplanes of equal sums of different subsets. The remaining set is open and nonempty. The number of weights is $N=|E(G)|+4q=\Theta(v)$.

For an integer point write $(a,t)$ for the padded centre, set $B=2^{N+1}/\rho_q$, and take weights $Ba_i+2^{i-1}$ for $1\le i\le N$, with target $Bt$. The tags have total below $B\rho_q/2$. After division by $B$, the segment adding them stays inside both tolerances and cannot close the integer gap. Distinct masks have different residues modulo $B$. Scaling to integer data preserves all conclusions, and an open neighbourhood follows from the same strict bounds.
\end{proof}

\section{Two consequences of the transfer}

\lead{Distance to a specified system}
Suppose $Cx=d$ has a common order-$q$ functional and the observed data are base weights $a$, added weights $a'$ and target $t$. For a row combination $\lambda$ and a group scale $\alpha>0$ put $e=a-C^\top\lambda$ and $\tau=t-\lambda^\top d-\alpha k$. Then
\[
 \max_{x\in\{0,1\}^n}|\tau-e^\top x|
       =\frac{|2\tau-\sum_i e_i|+\sum_i|e_i|}{2}.
\]
This follows by writing the affine form in spins and aligning the signs. With $m=4q$, an upper bound of $\alpha(q+1)/2$ on this expression and $\sum_i|a'_i-\alpha|\le\alpha\rho_q$ suffice for survival. These are linear constraints after introducing absolute-value variables. For equal added weights one may instead use the first tolerance of Theorem~\ref{S:th:transfer}. The assumed source system and its witness are essential. Meeting the bounds alone says nothing about infeasibility.

\lead{Preserving the first refuting order}
If the source has first refuting order $q+1$, there is an open family after padding with the same first order and the same $h_{\rm all}$. At zero scale an order-$(q+1)$ functional would restrict to one on the source. Normalized positive truncated Boolean moments form a compact set before the equation is imposed. Indeed monomials through the root budget are idempotents of mass in $[0,1]$, and every higher moment in the budget is a pairing of two such monomials, bounded by Cauchy--Schwarz. The conditions are closed. Thus along convergent coefficient sequences a converging subsequence of functionals preserves feasibility. Infeasibility at order $q+1$ persists for sufficiently small positive group scale. At that scale Theorem~\ref{S:th:transfer}(2) gives survival at order $q$ throughout a neighbourhood. Shrinking it preserves the missing target and all signed comparisons. The size of this neighbourhood may depend on the source.

\lead{Interpretation, and what Lean proves about Part II}
The separation concerns the single raw equation. The tags themselves give an elementary modular proof of infeasibility. In Lean, \texttt{Slice.transfer} and \texttt{Stable.independent} verify the two transfer statements. For the clause construction, \texttt{Scope18.paper19} uses $N=(770\cdot36\cdot2^{84}+4)q$ for all sufficiently large $q$. The matching-theorem invocation in the written proof remains an external dependency. The declarations \texttt{Distance.box}, \texttt{Distance.linear\_iff} and \texttt{Distance.transfer} cover the distance test. The leading-digit inequality with two other nonzero groups is checked in \texttt{FiveLocal.lean}.

\clearpage
\part{Two Proof Measures for Random Midpoints}\label{part:random}

\noindent\fcolorbox{ink!45}{ink!4}{\parbox{\dimexpr\textwidth-2\fboxsep-2\fboxrule}{\small\setlength{\parskip}{4pt}\textbf{Part III in brief.} Draw $n$ independent uniform integers from $1$ through $2^n$. Condition on an even total, greatest common divisor one and the absence of a subset summing to half the total. We compare two ways to certify this absence for the same random equation. With probability tending to one, the first refuting sum-of-squares order, divided by $n$, lies between $1-1/\sqrt2$ and $(4+\sqrt2)/14$ up to any fixed outward tolerance. The upper bound follows by representing one truncated functional by two signed measures that vanish near opposite corners of the cube. Their agreement on a common marginal yields a necessary inequality on the largest weights. Under the same conditioning, the probability that a single integer split eliminates the real box slice is $(2+o(1))n/3^n$. Nearly every such split success occurs on an instance with exactly one weight indivisible by three. A weighted-median argument reduces the unrestricted split normal to arithmetic errors at finitely many denominators, allowing the exceptional contribution from every larger denominator to be bounded together.}}
\bigskip

\section{Two questions on the same probability space}

If a Boolean equation has no solution, a short refutation can depend strongly on which proof rules are available. For the midpoint equation a global split is particularly natural. Its real relaxation is centrally symmetric and always contains the centre. A single suitable integer direction can exclude that entire slice. A second possibility is a polynomial identity that derives a negative constant from squares and the given equation. We quantify each possibility under the same conditioning.

Let $w_i$ be independent and uniform on $\{1,\dots,M\}$ with $M$ even. Put $W=\sum_i w_i$, $T=W/2$ and $g(x)=w^\top x-T$. Define
\[
 \cH=\{W\text{ even},\ \gcd(w_1,\ldots,w_n)=1\},
 \qquad
 \cP=\cH\cap\{g\text{ has no zero in }\{0,1\}^n\}.
\]
The first refuting order $q_*$ is the least $q$ admitting a Boolean identity of the form
\begin{equation}\label{M:eq:cert}
  -1=\sum_i p_i^2+gv,\qquad \deg p_i\le q,\quad \deg v\le2q-1 .
\end{equation}
All coefficients are real. Degrees refer to multilinear representatives. On a missing target the interpolant of $-1/g$ ensures existence. Let $\cS$ be the event that some $u\in\ZZ^n$, $k\in\ZZ$ satisfy
\[
  k<u^\top x<k+1\qquad\text{for every }x\in\cX
  :=\{x\in[0,1]^n:w^\top x=T\}.
\]
Both branches of the associated integer disjunction then miss $\cX$.

\begin{theorem}\label{M:th:main}
For $M=2^n$ and each fixed $\varepsilon>0$,
\begin{align}
 \prob\left(1-\frac1{\sqrt2}-\varepsilon
  <\frac{q_*}{n}\le\frac{4+\sqrt2}{14}+\varepsilon
  \ \middle|\ \cP\right)&\longrightarrow1,\label{M:eq:band}\\
 \prob(\cS\mid\cP)&=(2+o(1))\,n\,3^{-n}.\label{M:eq:rare}
\end{align}
Moreover $\prob(\cA\mid\cS\cap\cP)\to1$, where $\cA$ means that exactly one weight is nonzero modulo three.
\end{theorem}

The first two conclusions concern draws from $\cP$. The last restricts that population again to $\cS\cap\cP$. In particular, passing from $\cH$ to $\cP$ changes a denominator. Since $\cS$ rules out a Boolean point on the slice, $\prob(\cS\mid\cP)=\prob(\cS\mid\cH)/\prob(\cP\mid\cH)$ whenever the conditional probabilities are defined. For example, by the product rule they imply
\[
 \prob(\cA^c\cap\cS\mid\cP)
 =\prob(\cA^c\mid\cS\cap\cP)\prob(\cS\mid\cP)
 =o(n\,3^{-n}).
\]
They give no estimate of the typical proof order inside this smaller population.

The first assertion brackets an order between about $0.29289n$ and $0.38673n$. The budget on the identity is twice the order. Existence of a limiting normalized order remains open. The second assertion concerns the event that a direction exists, with no bound on its coefficients. It also gives the probability of an empty first split closure for this unlifted slice. If the centre survives, its membership in the hull is immediate. Otherwise the value of the integral direction at the centre must be the half-integer $k+1/2$. Reflection then exchanges the two closed sides. A surviving point and its complement average to the centre. If no disjunction eliminates the slice, all the hulls share this point.

\lead{Context}
Borgs, Chayes and Pittel~\cite{BCP} analyze the phase transition for perfect integer partitions. Here we condition on an actual failure of exact partition and study the available proofs. Pataki and Tural~\cite{PT} give a single branching certificate for almost all right-hand sides at density at most $1/(2n)$. Our target is determined by the weights and the density is near one. Grigoriev~\cite{G} and Lee, Prakash, de Wolf and Yuen~\cite{LP} treat the symmetric polynomial obstruction. Arbitrary weights destroy the symmetry behind that argument. We recall the needed outer-layer lemma from~\cite{K2} with a full proof, and develop the opposite-corner test separately. These measures do not give a running-time bound for unrestricted decision procedures.

\section{The effect of conditioning}\label{M:sec:cond}

The even-total event has probability $1/2$. By a union bound the chance of a nontrivial common divisor is at most $\sum_{j\ge2}j^{-n}=O(2^{-n})$. For example, bound the tail after $j=2$ by $\int_2^\infty t^{-n}\,dt$. Hence $\prob(\cH)=1/2+O(2^{-n})$.

Write $w_i=r_i+(M/2)b_i$ with independent uniform remainders $r_i\in\{1,\ldots,M/2\}$ and independent fair bits $b_i$. For a fixed sign vector $\sigma$, a necessary condition for $\sum_i\sigma_i w_i=0$ is divisibility of $\sum_i\sigma_i r_i$ by $M/2$. It has probability $2/M$, by first exposing all but one remainder. Given the remainders, the signed bit sum is a translate of a binomial variable with parameters $n,1/2$, whose largest atom is $O(n^{-1/2})$. A union bound over the $2^n$ sign vectors gives
\[
  \prob(\exists x\in\{0,1\}^n:g(x)=0)
       =O\left(\frac{2^n}{M\sqrt n}\right).
\]
In particular $\prob(\cP)=1/2+o(1)$ at $M=2^n$. Thus any event of probability $1-o(1)$ remains typical under this conditioning. For the rare event a stronger observation is essential. Since $\cS$ itself implies that the target is missing, we have
\begin{equation}\label{M:eq:cond}
 \prob(\cS\mid\cP)=\prob(\cS\mid\cH)\,\frac{\prob(\cH)}{\prob(\cP)} .
\end{equation}
An additive $o(1)$ estimate on the numerator would lose the entire asymptotic in~\eqref{M:eq:rare}.

\section{Two signed extensions of one moment functional}

For this section the positive weights and the target may be arbitrary. Let $b_j$ be the sum of the $j$ largest weights, $b_0=0$. Write $V_i$ for functions on the cube of degree at most $i$, and $V_{-1}=0$. An order-$q$ functional $L$ on $V_{2q}$ satisfies
\[
 L(1)=1,\qquad L(p^2)\ge0\ (p\in V_q),\qquad
 L(gv)=0\ (v\in V_{2q-1}).
\]
Such a functional exists exactly when~\eqref{M:eq:cert} fails. To see this, quotient $V_{2q}$ by $gV_{2q-1}$. The square cone there spans the quotient since each monomial through degree $2q$ is a product of two elements of $V_q$. The identity Gram matrix on the spin characters of degree at most $q$ maps to a positive multiple of $1$. Thus $1$ is interior in the span. If $-1$ is outside, separation from the relative interior gives a nonzero linear functional nonnegative on the cone, strictly positive at $1$. Normalize and pull it back. If the quotient vanishes, the refutation already follows from the equation.

\begin{proposition}[Opposite corners]\label{M:prop:upper}
Suppose the target is missing. Put $d=n-2q$ and $k=q-1$. If $0\le d\le k$ and
\begin{equation}\label{M:eq:upper}
                       2b_{d+k}-b_{2d}>W,
\end{equation}
then $q_*\le q$.
\end{proposition}

\begin{proof}
Suppose $L$ survives. Identify a point with its support and write $\chi(x)=(-1)^{|x|}$. Represent $L$ by signed masses $\mu(x)$ by extending it linearly to all functions. The orthogonal complement of $V_i$ under ordinary summation is $\chi V_{n-i-1}$. Indeed, every monomial of degree below $n$ has zero alternating sum, and the dimensions agree. We may thus change the extension by any vector in $\chi V_{d-1}$. Values on sets of size below $d$ determine such a polynomial freely by triangular interpolation. Choose the extension $\mu_0$ which vanishes on these sets. For $d=0$ no adjustment is needed.

Since $g\mu_0$ annihilates $V_{2q-1}$, we obtain
\[
 h=\chi g\mu_0\in V_d,\qquad
 h(x)=\sum_{|A|=d} h(\one_A)x_A,\qquad x_A=\prod_{i\in A}x_i .
\]
The second equality uses vanishing on smaller sets. We next constrain the possible coefficients of this homogeneous polynomial.

If $|S|=s\le k$ and $w(S)>W-T$, put $I=\prod_{i\in S}(1-x_i)$. Then
\[
       -gI=(T-W+w(S))I+\sum_{i\notin S}w_i I(1-x_i).
\]
The left side has expectation zero and all terms on the right have nonnegative expectation, since the indicators are idempotents of degree at most $q$. Thus $L(I)=0$. Any further assignment of at most $q-s$ free coordinates has zero mass by the same partition into nonnegative atoms. Splitting a monomial on the face into at most $q-s$ factors and at most $q$ further factors, Cauchy--Schwarz shows $L(If)=0$ for free-coordinate degree at most $2q-s$.

On the face the signed density $\chi\mu_0$ therefore has degree at most $(n-s)-(2q-s)-1=d-1$. It vanishes below layer $d$, so interpolation makes it identically zero there. In particular $h(\one_A)=0$ for $A\cap S=\varnothing$. Since $g$ never vanishes, each point of nonzero $\mu_0$ mass contains a $d$-set $A$ outside which every $k$-set has weight at most $W-T$.

Repeat from the opposite corner by complementing the variables. We obtain a second extension $\mu_1$ whose nonzero points each omit a $d$-set $B$ outside which every $k$-set has weight at most $T$. Set $J$ equal to the $d+k$ heaviest items. The two extensions agree on all assignment masses on $J$ because $d+k\le2q$. Some such mass is nonzero since their sum is one. Choose points extending that assignment with nonzero mass in each extension. Their associated $A,B$ satisfy $A\cap B\cap J=\varnothing$.

As $|J|\ge2d$, enlarge $A\cap J,B\cap J$ to disjoint $d$-sets $A',B'$ in $J$. Each of $J\setminus A'$ and $J\setminus B'$ has size $k$ and lies outside $A$ and $B$, respectively. Adding the resulting bounds gives
\[
          W\ge 2w(J)-w(A'\cup B')\ge 2b_{d+k}-b_{2d},
\]
contradicting~\eqref{M:eq:upper}.
\end{proof}

For example, take weights $(40,36,34,30,20,5,4,3,2,1)$ and $T=175/2$. At $q=4$ the parameters are $d=2$, $k=3$ and $2b_5-b_4=180>175$. Looking at the zero corner alone leaves a candidate, since deleting the two heaviest items leaves a top triple of weight $84$. Compatibility between the two corners gives the stronger test.

\subsection{A lower certificate from the outer layers}

\begin{lemma}\label{M:lem:outer}
If $n\ge2q+1$ and $b_q<T<W-b_{q-1}$, then an order-$q$ functional exists.
\end{lemma}
\begin{proof}
Put $Y=|x|$, $\beta=n-q$, $C=\{q<Y\le\beta\}$ and $H(Y)=\prod_{j=q+1}^{\beta}(Y-j)$. On the complement of $C$ the denominator below is strictly negative at the lower end and strictly positive at the upper end. Define
\[
                  F_g(f)=\sum_{x\notin C}\chi(x)H(Y)f(x)/g(x).
\]
Alternating summation kills $F_g(gv)$ for $v\in V_{2q-1}$.

The kernel of restriction of $V_{n-q-1}$ to $C$ is $HV_{q-1}$. In fact for each $A\in C$,
\[
             \prod_{i\notin A}(1-x_i)\prod_{j=q+1}^{|A|-1}(Y-j)
\]
isolates $A$ on $C$ within degree $n-q-1$. Restriction is onto, and its kernel thus has dimension $\sum_{j=0}^{q-1}\binom nj$ by binomial symmetry. Multiplication by $H$ on $V_{q-1}$ is injective by interpolation on sets of size at most $q-1$, and gives this many independent elements of the kernel.

The radical of $F_g(pf)$ on $V_q$ equals $gV_{q-1}$. Indeed if $p$ lies in the radical, the function $Hp/g$ off $C$ extended by zero on $C$ belongs to $V_{n-q-1}$ by alternating orthogonality. It is thus $Hv$ with $v\in V_{q-1}$. The identity $p=gv$ on layers through $q$ implies it everywhere. The reverse inclusion follows from the equation tests. Multiplication by $g$ here is injective by the same interpolation argument, so the form has rank $\binom nq$.

Deform $g$ linearly to $Y-\beta$. The signs off $C$ stay strict and the rank just computed stays constant, so the inertia is unchanged. At the endpoint, set $P=H/(Y-\beta)$. The full alternating sum of $P f^2$ is zero since its degree is below $n$. Adding back the omitted layer gives
\[
 (-1)^{\beta+1}F_{Y-\beta}(f^2)=P(\beta)\sum_{Y=\beta}f^2\ge0 .
\]
Thus the same signed form is positive semidefinite at the start. If its value on $1$ were zero, every degree-$q$ or lower monomial would have zero expectation by Cauchy--Schwarz, hence zero norm by idempotence. This contradicts positive rank. Normalize to finish.
\end{proof}

\section{From top weights to an interval of orders}

Let $F(s)=s-s^2/2$ for $0\le s\le1$. Under the unconditioned product law with $M=2^n$,
\begin{equation}\label{M:eq:profile}
        \max_{0\le j\le n}\left|\frac{b_j}{nM}-F(j/n)\right|
        \ \longrightarrow\ 0\qquad\text{in probability}.
\end{equation}
To prove this, count the fraction of scaled observations $w_i/M$ exceeding $t$. At each point of a fixed uniform mesh of $[0,1]$ this fraction converges in probability to $1-t$, by the variance bound $1/(4n)$ and a rounding error at most $1/M$. Monotonicity bounds the discrepancy between mesh points by the mesh width plus the largest mesh error. Letting the width decrease proves uniform convergence. Integrating the minimum of this empirical fraction and $j/n$ gives $b_j/(nM)$ exactly. The limiting integral is $F(j/n)$, with uniform error bounded by the preceding discrepancy.

\begin{proof}[Proof of~\eqref{M:eq:band}]
For any fixed $0<\rho<1-1/\sqrt2$, take $q=\lfloor\rho n\rfloor$. Then $F(\rho)<1/4$. Since $W/(nM)\to1/2$ in probability, Lemma~\ref{M:lem:outer} gives survival with probability tending to one.

Next take $(4+\sqrt2)/14<\rho<1/2$. For $q=\lfloor\rho n\rfloor$ we eventually have $0\le d\le k$. By~\eqref{M:eq:profile} the normalized left side of~\eqref{M:eq:upper} tends in probability to
\[
     2F(1-\rho)-F(2-4\rho)=1-4\rho+7\rho^2>\tfrac12 .
\]
The limiting strict inequality holds above the larger root of $7\rho^2-4\rho+1/2=0$. Proposition~\ref{M:prop:upper} applies on missing targets. By Section~\ref{M:sec:cond}, both high-probability estimates hold conditionally on $\cP$. Choose the two values of $\rho$ strictly within the outward tolerances, absorbing rounding.
\end{proof}

\section{Why the exceptional direction has denominator three}

\begin{lemma}\label{M:lem:phase}
For integer $u$, a split normal to $u$ eliminates $\cX$ if and only if $\sum_i u_i$ is odd and
\[
                     \min_{\lambda\in\R}\|u-\lambda w\|_1<1 .
\]
If $W$ is even and a split exists, it has a representative with minimizing phase $a/d\in[0,1/2]$ in lowest terms, with $d\mid w_i$ at some pivot coordinate $i$.
\end{lemma}
\begin{proof}
In coordinates $s=2x-\one$, the slice is $\|s\|_\infty\le1$, $w^\top s=0$. The interval of $u^\top x$ values is centred at $\sum_i u_i/2$, so its centre must be a half-integer and its half-length less than $1/2$. The maximum of $u^\top s$ is at most $\|u-\lambda w\|_1$ for every $\lambda$. Equality is obtained at a weighted median of $u_i/w_i$ with weights $w_i$. Set $s_i$ equal to the sign of $u_i-\lambda w_i$ off ties, and choose the tied coordinates in $[-1,1]$ to balance $w^\top s$. The median property makes this possible. A median may be chosen at an observed ratio. Translating $u$ by integer multiples of $w$ and reversing its sign preserve the parity condition and the minimum. This gives the stated representative.
\end{proof}

At that phase put $v_i=aw_i-du_i$. Necessarily
\[
                \sum_i|v_i|<d,\qquad
                \sum_i|v_i|\equiv\sum_i v_i\equiv d\pmod2 .
\]
For $d=1$ these conditions conflict. For $d=2$ all errors vanish, which forces all weights even. For $d=3$ exactly one error has magnitude one. Conversely on $\cA$ round $w_i/3$ to the nearest integer $u_i$. Then $\|u-w/3\|_1=1/3$ and the even total forces $\sum_i u_i$ odd. This proves the desired equivalence for denominator three under $\cH$.

Write $a_0=\lfloor M/3\rfloor$ and $s=-(a_0\bmod 2)$. The signed parity sums on multiples and nonmultiples of three are $s$ and $-s$, respectively. Taking the even part of the count gives
\begin{equation}\label{M:eq:parity}
        \prob(\cA\mid W\text{ even})
       =\frac n{M^n}\left[a_0^{n-1}(M-a_0)-s^n\right].
\end{equation}
On $\cA$ any common prime divisor $p$ differs from three. The $n-1$ ordinary entries are then multiples of $3p$ and the remaining entry a multiple of $p$. Consequently
\[
        \prob(\cA,\ \gcd(w)>1)\le n\,3^{1-n}\sum_{j\ge2}j^{-n}.
\]
Uniformly for even $M\ge n^2$, the relative rounding error contributed by $a_0$ in~\eqref{M:eq:parity} is $O(n/M)$. We conclude that $\prob(\cA\mid\cH)\sim 2n3^{-n}$.

\subsection{All larger denominators together}

\begin{proposition}\label{M:prop:uniform}
Uniformly for even integers $n^2\le M\le(n/64)^n$,
\[
          \prob(\cS\setminus\cA\mid\cH)=o(n3^{-n}).
\]
\end{proposition}
\begin{proof}
Fix a pivot and reveal its weight before conditioning on $\cH$. For a fixed reduced pivot phase $a/d$ each of the other $\ell=n-1$ errors lies in a residue class determined by its weight. Each specified residue has probability at most $\lceil M/d\rceil/M$ by coprimality, independently across coordinates. Discarding the parity restriction and pivot error, the probability of success at this phase is at most
\[
       B_\ell(d-1)\left(\frac{\lceil M/d\rceil}{M}\right)^\ell ,
 \qquad
 B_\ell(R)=\sum_{j=0}^{\min(\ell,R)}2^j\binom\ell j\binom Rj .
\]
Here $B_\ell(R)$ counts integer vectors of $\ell_1$ norm at most $R$ by their support, signs and positive magnitudes. Centre disjoint unit cubes up to their boundaries at these points. Their union lies in the ball of radius $R+\ell/2$, giving $B_\ell(R)\le 2^\ell(R+\ell/2)^\ell/\ell!$.

For $4\le d\le\sqrt\ell$ encode each vector by at most $\lceil\sqrt\ell\rceil$ signed coordinate steps padded with zeros. The contribution per phase is at most
\[
 (2\ell+1)^{\lceil\sqrt\ell\rceil}4^{-\ell}
                  \exp(\ell\sqrt\ell/M)=4^{-\ell}\exp(o(\ell)).
\]
For $\sqrt\ell<d<\ell$ use the volume bound, $\ell!\ge(\ell/e)^\ell$ and $\lceil M/d\rceil/M\le 2/d$. This gives at most $(6e/\sqrt\ell)^\ell$ per phase. These two ranges together have at most $n\ell^2$ pivot and phase choices.

Finally, for $d\ge\ell$ the same volume bound gives $(6e/\ell)^\ell$. Conditional on the pivot value $w_i$, every candidate phase is a ratio with denominator $w_i$ before reduction. Thus there are at most $M$ candidates for this pivot, even though their reduced denominators vary. The total is bounded by
\[
       nM(6e/\ell)^\ell=o(n3^{-n})
\]
because $6e/64<1/3$ and $\ell=n-1$. All estimates are uniform in the asserted range. Conditioning on $\cH$ costs a bounded factor.
\end{proof}

\begin{proof}[Proof of~\eqref{M:eq:rare} and the conditional claim]
For all sufficiently large $n$, $M=2^n$ lies in the range of Proposition~\ref{M:prop:uniform}. The denominator-three event contributes $(2+o(1))n3^{-n}$ under $\cH$ and all other successes contribute a lower-order term. Equation~\eqref{M:eq:cond} gives the same leading term under $\cP$. Since $\cA\cap\cH\subseteq\cS\cap\cH\subseteq\cP$, the conditional assertion follows by division.
\end{proof}

\section{Interpretation and verification}

The estimates address different scales. The proof-order bound comes from a law of large numbers for the largest weights. The one-split probability is controlled by a rare arithmetic event that disappears in such a limit. The result describes the population of successful instances, without asserting uniqueness of a normal on any particular one.

\lead{What Lean proves about Part III}
The Lean declaration \texttt{Scope18.paper10} treats $M=2^n$. Its first part states convergence to zero of the conditional probability outside the order interval. Its second part states that $3^n\prob(\cS\mid\cP)/n$ tends to two. The archive also contains \texttt{RareSplit.atypical\_given\_split}. The supplementary theorem \texttt{given\_split} in \texttt{FiveLimits.lean} proves the equivalent positive conditional limit, and \texttt{center\_pair} supplies a pair of survivors with midpoint at the centre. The uniform range in Proposition~\ref{M:prop:uniform} and the passage from these pairs to the intersection of convex hulls use the text.

\clearpage
\part{Sparse Branching with Sum-of-Squares Leaves}\label{part:branch}

\noindent\fcolorbox{ink!45}{ink!4}{\parbox{\dimexpr\textwidth-2\fboxsep-2\fboxrule}{\small\setlength{\parskip}{4pt}\textbf{Part IV in brief.} A branching proof of a Boolean contradiction may ask integer threshold questions and use a static sum-of-squares refutation at each leaf. Suppose that the root admits an order-$Q$ pseudoexpectation, each question uses at most $w$ coordinates, and each leaf has degree budget $2d$. We prove that the tree has at least $2^{\lfloor (Q-d)/w\rfloor}$ leaves for $Q\ge d$. The proof conditions only when both answers have positive mass. A single reserve of $w$ degrees then validates all earlier branch inequalities, even when their supports overlap. We apply the bound to a positive integer equality obtained by packing random clauses. The lower bound holds simultaneously for every digit order and every naming of the coordinates, even if the leaves are also given the individual digit equations.}}
\bigskip

\section{Counting leaves when the branches have small support}

A single integer split can settle a contradiction that survives many levels of sum of squares. For example, if $n=2r$ and $\sum_i x_i=r+1/2$, splitting on whether $\sum_i x_i\le r$ makes both sides linearly inconsistent. The fractional cardinality construction of Grigoriev~\cite{G,Pot} survives through order $r$ on the original cube. This example uses all $n$ variables in one question. What changes if a question may use only a few?

Work in the real algebra of functions on a Boolean cube. Degree means multilinear degree, $V_j$ denotes the space through degree $j$, and $V_j=0$ for $j<0$. Let $\mathcal E$ be a system of affine equalities $e=0$ and $\mathcal A$ a system of affine inequalities $a\ge0$. An order-$Q$ pseudoexpectation $L$ is linear on $V_{2Q}$, has $L(1)=1$, and satisfies
\[
 L(p^2)\ge0,\quad L(ev)=0,\quad L(af^2)\ge0
 \qquad(p\in V_Q,\ v\in V_{2Q-1},\ f\in V_{Q-1}).
\]
The equality and inequality conditions hold for all their respective inputs.

A proof is a binary tree. Each occurrence of a leaf is counted, including occurrences with identical certificates. The bound below concerns this tree size. A proof that shares a descendant between different paths needs a separate size analysis. At an internal vertex the two children assume $g\ge0$ and $h\ge0$, respectively, where exactly one holds at each Boolean point. Each slack depends on at most $w$ coordinates. The usual integer split has $g=b-c^\top x$ and $h=-1-g$, with $b,c$ integral and $|\mathrm{supp}(c)|\le w$. Let $\mathcal H$ denote the path slacks. A leaf supplies an identity
\begin{equation}\label{B:eq:leaf}
 -1=\sum_i p_i^2+\sum_{e\in\mathcal E}e v_e
   +\sum_{a\in\mathcal A,i}a f_{ai}^2+\sum_{g\in\mathcal H,i}g r_{gi}^2,
\end{equation}
where the four degree limits on $p,v,f,r$ are $d,2d-1,d-1,d$. All sums are finite. Allowing $r$ to have degree $d$ gives the leaf extra power over the usual total budget $2d$ for affine path inequalities.

\begin{theorem}\label{B:th:tree}
For $w\ge1$, every such tree with $S$ leaves satisfies
\[
 S\ \ge\ 2^{\left\lfloor\max\{Q-d,0\}/w\right\rfloor}
\]
whenever the root has an order-$Q$ pseudoexpectation. The coefficients and depth are unrestricted.
\end{theorem}

\lead{Relation to branching proofs}
Stabbing Planes~\cite{stab} uses general integral disjunctions with linear infeasibility at leaves. Gl\"aser and Pfetsch~\cite{GP} obtain lower bounds for general disjunctions via interpolation. Here the resource is support, and a leaf may use a separate static sum-of-squares certificate, of arbitrary length. The proof builds on the zero-mass principle for pseudoexpectations that also appears in the size--degree trade-off of Atserias and Hakoniemi~\cite{AH}. We track the number of leaves directly. The tree has no shared subproofs or new variables along its paths. Products of several path slacks are outside~\eqref{B:eq:leaf}.

\section{Remembering earlier decisions}

For $U$ a set of at most $w$ coordinates and $\eta\in\{0,1\}^U$, let $J_\eta$ be the product of the literals specifying $\eta$. Call it an atom on $U$. The atoms partition unity and are idempotent. At order $u\ge w$ their masses are nonnegative and sum to one. The same is true of the two events at a split, whose indicators are sums of atoms. For each path inequality we remember that all atoms violating it have mass zero.

\begin{lemma}\label{B:lem:step}
Suppose the current order is $u\ge w$. If one child event has mass one, its path condition may be recorded at the same order. If both have positive mass, either child with indicator $I$ can be entered at order $u-w$ by setting
\[
                   L'(p)=L(Ip)/L(I).
\]
In both cases all the recorded zero masses remain zero whenever the new order is at least $w$.
\end{lemma}
\begin{proof}
For a mass-one event each rejected atom has mass zero by nonnegativity. In the second case $I^2=I$, so $L(Ip^2)=L((Ip)^2)\ge0$ for $\deg p\le u-w$. For an input localizer the same identity applies with $\deg p\le u-w-1$. A permitted equality multiplier times $I$ has degree at most $2u-1$. This verifies all root conditions. Rejected atoms at the new split vanish pointwise after multiplication by $I$. For a previously rejected atom $J$, Cauchy--Schwarz on $V_u$ gives $L(IJ)^2\le L(I^2)L(J^2)=0$. No disjointness of the supports is required.
\end{proof}

\begin{lemma}\label{B:lem:local}
At order $u\ge d+w$, the zero masses for a recorded slack $g$ imply $L(gp^2)\ge0$ for all $p\in V_d$.
\end{lemma}
\begin{proof}
Use the atoms on the support of $g$. For a rejected atom $J$ and a squarefree monomial $m$ of degree at most $d$, the functions $Jm$ and $J(1-m)$ are idempotents in $V_u$. Their masses are nonnegative and add to zero. Thus both have zero squared norm. A linear combination gives $L((Jp)^2)=0$, by Cauchy--Schwarz. Consequently
\[
               L(gp^2)=\sum_\eta g(\eta)L((J_\eta p)^2)\ \ge\ 0,
\]
since only nonnegative slacks contribute. The order requirement is the same for every earlier condition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{B:th:tree}]
Put $a=\lfloor\max\{Q-d,0\}/w\rfloor$. Suppose $S<2^a$, so $a\ge1$. Follow the unique mass-one child whenever possible. Otherwise choose a child with fewer leaves, breaking ties either way, and condition as in Lemma~\ref{B:lem:step}. Each conditioning leaves at most half the current leaves, so there are at most $a-1$ such steps. Throughout the walk the order is at least $Q-w(a-1)\ge d+w$. At the reached leaf all terms on the right of~\eqref{B:eq:leaf} have nonnegative expectation by Lemma~\ref{B:lem:local} and the root conditions. The left has expectation $-1$.
\end{proof}

For the dense split in the opening example, the indicator of $\sum x_i\ge j$ has coefficient $(-1)^{n-j}\binom{n-1}{j-1}$ on the full monomial, by alternating binomial summation. The obstruction to applying Lemma~\ref{B:lem:step} at low order is already visible in the indicator itself.

\section{A single positive equality with the same lower bound}

Filmus, Hrube\v{s} and Lauria~\cite[Section~4]{FHL} already pack many equalities into one using a large base. We use small radices and retain the original rows as permitted axioms, so the proof below also tests branching after every row has been revealed.

Choose $128n$ clauses independently. In each, choose three distinct ordered variables uniformly and a uniform forbidden assignment on them. Use $n$ pairs of Boolean variables $z_{i,0},z_{i,1}$ and three new bits per clause. If clause $j$ forbids $(b_1,b_2,b_3)$ on $(i_1,i_2,i_3)$, write $U_j=\sum_{\ell=1}^3 z_{i_\ell,b_\ell}$. The rows and their radices are
\[
\begin{array}{ll}
 z_{i,0}+z_{i,1}=1 & \text{radix }4,\\
 U_j+y_{j,1}+y_{j,2}+y_{j,3}=2 & \text{radix }8 .
\end{array}
\]
In any order multiply each row by the product of all earlier radices and add the equalities. This gives $a^\top z'=b$ in $N=386n$ coordinates, where $z'$ collects all bits. The left digit never reaches its radix. The packed equality therefore holds exactly when every row holds. A pair records the selected value, and the clause row admits slack bits precisely when $U_j\le2$.

\lead{Order of choices}
Draw the clauses once. The same event will certify every permutation of coordinates and every ordering of these rows. In particular, the order may depend on the sampled clauses. There are $2n+3(128n)=386n$ bits. The size parameter below counts a binary listing of the coefficients and target. Using $2\lceil\log_2(v+1)\rceil+1$ bits for each nonnegative integer $v$ gives the same order of growth.

\begin{theorem}\label{B:th:packed}
Let $Q=\lfloor n/(\Cst)\rfloor$. With probability $1-o(1)$ the packed equality has no Boolean solution and every proof in the model of Theorem~\ref{B:th:tree} satisfies that theorem's lower bound with this $Q$. The assertion is simultaneous over all digit orders, all coordinate permutations, $w\ge1$ and $d\ge0$, even with all digit equations granted at the root. Every weight is positive, the largest weight lies in $[2^{N-3},2^N)$, and the ordinary binary listing has length $\Theta(N^2)$.
\end{theorem}

The random source is the linear-level phenomenon proved for XOR-implied predicates by Schoenebeck~\cite[Theorem~12 and Lemma~13]{Schoen}. We include an elementary specialization to fix the constant and specify the sampling model. In particular no conditioning on a favourable ordering is needed.

\begin{lemma}\label{B:lem:source}
Set $D=\lfloor n/(12\cdot2^{84})\rfloor$. With probability tending to one there is no satisfying assignment, yet there is an order-$D$ pseudoexpectation on the original variables giving every forbidden triple mass zero.
\end{lemma}
\begin{proof}
The expected number of satisfying assignments is $2^n(7/8)^{128n}=o(1)$. We next show that with high probability each $j$-set of clauses, $1\le j\le12D$, meets more than $7j/4$ distinct variables. For $v=\lfloor 7j/4\rfloor$ a union bound gives
\[
 \binom{128n}{j}\binom nv(v/n)^{3j}
 \le \left[2^{13}(j/n)^{1/4}\right]^j .
\]
Indeed the probability of containment for a single triple is at most $(v/n)^3$, and the binomial estimate $(en/v)^v$ increases with $v\le n$. Substitution of $7j/4$ gives the displayed constant bound. The bracket is at most $2^{-8}$ and tends to zero for each fixed $j$, so the sum tends to zero.

Use spins $s_i\in\{-1,1\}$ and write $\chi_A=\prod_{i\in A}s_i$. For each triple $C$ choose $\tau_C\in\{-1,1\}$ opposite to the product of the forbidden signs. For a set $J$ of clauses let $\partial J$ be the variables occurring an odd number of times and $\tau_J$ the product of its signs. If $0<|J|\le12D$, more than $|J|/2$ variables occur exactly once, since there are $3|J|$ occurrences and more than $7|J|/4$ variables.

For $|A|\le2D$ set $L(\chi_A)=\tau_J$ if $\partial J=A$ for some $|J|\le4D$, and set it to zero otherwise. Two different witnesses would have nonempty symmetric difference of size at most $8D$ with empty boundary. Thus $L$ is well defined and normalized. On sets of size at most $D$, relate $A,B$ if $L(\chi_{A\triangle B})\ne0$. This is an equivalence relation. For transitivity take the symmetric difference of two witnesses. It has size at most $8D$ and boundary size at most $2D$, so expansion reduces its size to at most $4D$. The signs multiply. Choosing a representative in each class therefore writes its Gram block as an outer product of a sign vector with itself. This proves positivity.

For any clause $C$ and $A\subseteq C$, toggling that clause relates the witnesses for $A$ and $C\setminus A$. Again the boundary bound keeps the new size within $4D$ for $D\ge3$. Hence $L(\chi_C\chi_A)=\tau_C L(\chi_A)$. The forbidden assignment indicator $B_C$ is a linear combination of those $\chi_A$, while $\chi_C B_C=-\tau_C B_C$. Consequently $L(B_C)=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{B:th:packed}]
Replace $z_{i,b}$ by the corresponding literal and the three private bits by
$\mathbf1[U_j\le1],\mathbf1[U_j=0],0$. Each replacement has degree at most three. The pair residual becomes zero. The clause residual becomes the forbidden atom $B_C$, as the four cases $U_j=0,1,2,3$ show.

A zero atom on three bits kills every multiplier of degree at most $2D-3$. To see this for a monomial, separate at most $D-3$ factors so that at most $D$ remain. The product of the atom with these separated factors has zero norm, by splitting the atom into nonnegative refinements on at most $D$ bits. Apply Cauchy--Schwarz to the two factors. This improves the direct use of Cauchy--Schwarz, which alone would allow multipliers only through degree $D$.

Pulling back squares of order $Q=\lfloor D/3\rfloor$ and multipliers of degree $2Q-1$ now uses degrees at most $D$ and $2D-3$, respectively, before squaring or multiplying by the atom. All rows and every linear combination of them are valid under this same functional. Apply Theorem~\ref{B:th:tree}.

Finally $4^n8^{128n}=2^N$. Every coordinate occurs, and a coordinate at the last place has weight at least $2^N/8$. Numbering the clause rows from zero in their chosen order, a private bit in row $j$ has weight at least $8^j$. The sum of their binary lengths alone is quadratic in $n$. The upper bound follows from the radix product.
\end{proof}

\section{Scope and verification}

For fixed $d,w$ the result is exponential in $N$, hence exponential in the square root of the explicit listing length. It makes no lower-bound claim for unrestricted integer questions. The argument uses consistent moments along just one path.

\lead{What Lean proves about Part IV}
In Lean, \texttt{PackProof.Tree.charges} gives $2^k\le S$ for $d+wk\le Q$. The declaration \texttt{Scope18.paper09} includes the probability limit, the listing bounds and the simultaneous quantifiers of Theorem~\ref{B:th:packed}. The explicit bounds in that declaration are $8192n^2$ and $(N+1)(2N+1)$ under the length convention above. The formal construction sums characters over clause sets of size at most $8D$. Through degree $2D$ the expansion estimate above reduces every contributing set to size at most $4D$. Thus the two truncations agree on the moments used here. The equivalent inverse statement in \texttt{FiveLocal.lean} is useful for a prescribed leaf limit. If $S<2^k$, then $Q<d+wk$.

\clearpage
\appendix
\part*{Appendices}
\addcontentsline{toc}{part}{Appendices}

\section{Computations}\label{app:checks}
No proof in this paper depends on a computation. The programs listed here test the statements on small cases and check exact identities. They are supplied as ancillary files and are of two kinds.

\lead{Exact scripts of the project} For Part~I they compare the midpoint formulas on 2191 missing targets, verify both degree examples, and check the harmonic and pair identities behind Theorem~\ref{A:th:odd} (among them 2219 one-class pair identities, 11{,}250 two-class tests and more than \(10^5\) Gram entries). For Part~II they check 524 harmonic scalar identities, 50 perturbation radii and 259{,}385 local signed groupings. For Part~III they check parity and integer-ball counts and both root brackets. For Part~IV they check 64 signed clause cases, 19{,}900 tree splits and 105 threshold coefficients. All of them were run again for this version and passed.

\lead{Independent checks written for this version} These were written from the statements of the theorems, without using the project's programs. Several use a direct semidefinite test for the existence of a refutation of a given degree, in floating point, on instances chosen away from boundary cases.
\begin{itemize}
\setlength{\itemsep}{2pt}
\item \emph{Part~I.} On 47 random missing targets with \(h,m\le4\) and six values of \(u\), the least even degree computed by the semidefinite test equals the one given by Theorem~\ref{A:th:even}. The pinning test at the midpoint agrees with the table of Corollary~\ref{A:cor:mid} for all \(h\le6\), \(m\le8\), \(q\le7\) and seven values of \(u\). For two weights \(17\), six weights \(10\) and target \(33\) the computed degree is seven, as stated.
\item \emph{Part~II.} Case~1 of Theorem~\ref{S:th:transfer} was tested on three sources with an order-two functional, extended by four or six equal bits with random perturbations satisfying \(A\le k-q+1\): order two survived in all 16 extensions. The packed edge weights \(64^i+64^j\) on a cubic graph with eight vertices hit the target exactly at perfect matchings, over all 4096 selections. The final numerical inequality of the perturbation argument holds for \(q\le40\).
\item \emph{Part~III.} The two constants are \(0.29289\) and \(0.38673\). A simulation at \(n=12\) gives \(\Pr(\cH)\approx0.50\) and a hit probability of \(0.18\) given \(\cH\), consistent with Section~\ref{M:sec:cond}. For six conditioned samples at \(n=8\) the first refuting order was three in five cases and two in one; the theorem is asymptotic and this is only a sanity check.
\item \emph{Part~IV.} The slack substitution leaves the forbidden atom in all eight cases. For a small instance the packed equality holds exactly when every row holds, for all 120 digit orders and all 4096 assignments, with positive weights. The coefficient formula for the dense split and the numerical bracket in Lemma~\ref{B:lem:source} were verified. Theorem~\ref{B:th:tree} itself was not tested by computation.
\end{itemize}
The theorems of Parts~II--IV are asymptotic or probabilistic and cannot be tested at these sizes. The checks concern finite identities and small cases only.

\section{Verification status and use of AI tools}\label{app:status}
This section states, for the whole paper, what has been checked and how.

\lead{Written proofs} Every statement is proved in the text or attributed to a cited source. The proofs were developed in many rounds of drafting and adversarial checking. For this consolidated version the four parts were read, the cross-references were rebuilt and the computations of Appendix~\ref{app:checks} were carried out. The results have not been refereed.

\lead{Formal verification} A Lean~4 development accompanies the paper, and its principal declarations state main results of all four parts. A refutation of degree \(D\) in Lean is an identity \(-1=\sum_i s_i^2+g\,v\) on the Boolean cube with \(\deg s_i\le\lfloor D/2\rfloor\) and \(\deg v\le D-1\), as in Section~\ref{sec:guide}.

The development (241 modules, Lean~4.19.0, Mathlib~v4.19.0) was compiled from its sources on 24~December 2026 with warnings treated as errors: five modules in this run and 236 in runs made the same day in the same environment for the companion papers, from identical source files. All 241 compiled files are identical, byte for byte, to those recorded by the project. All 241 modules were then replayed in Lean's kernel at trust level zero: 3685 distinct theorems were checked and none skipped. The 134 indexed declarations, which include those in the table, depend on no axioms beyond \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}; the sources contain no \texttt{sorry} and no added axioms. The 39 most recent modules were also accepted by \texttt{lean4lean}, an independent implementation of the Lean kernel (539 theorem records); they contain the declarations of the table in the namespaces \texttt{RoundFive}, \texttt{RoundEight.Count} and \texttt{ElevenMid}. The older modules were not rechecked with it.

\begin{center}
\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}p{0.75cm}p{5.7cm}p{8.1cm}@{}}
\toprule
Part & Lean declaration & What it states\\
\midrule
I & \texttt{Scope18.paper17} & Theorem~\ref{A:th:even} for all \(h,m,q\) and \(u\ge1\), including attained targets, and an odd-budget test on the full moment form\\
I & \texttt{RoundEight.Count.paper17}, \texttt{RoundEight.Count.shortcut} & Theorem~\ref{A:th:odd} in both directions, and the extension from \(2q\) to \(2q+1\) when \(\max(h,m)\ge2q+1\)\\
I & \texttt{ElevenMid.pinned} & The pinning test at the midpoint is equivalent to the three-line table\\
II & \texttt{Slice.transfer}, \texttt{Stable.independent} & Both cases of Theorem~\ref{S:th:transfer}\\
II & \texttt{Scope18.paper19} & An open family with the stated properties on \(N=(770\cdot36\cdot2^{84}+4)q\) bits for all large \(q\), from a clause source\\
II & \texttt{Distance.transfer}, \texttt{RoundFive.leading\_groups} & The distance test, and the leading-digit inequality\\
III & \texttt{Scope18.paper10} & Both limits of Theorem~\ref{M:th:main} for \(M=2^n\)\\
III & \texttt{RoundFive.given\_split}, \texttt{RoundFive.center\_pair}, \texttt{RareSplit.atypical\_given\_split} & The conditional statement about the residue pattern, and a pair of survivors with midpoint at the centre\\
IV & \texttt{PackProof.Tree.charges}, \texttt{RoundFive.few\_leaves} & Theorem~\ref{B:th:tree}, in direct and inverse form\\
IV & \texttt{Scope18.paper09} & Theorem~\ref{B:th:packed}: the probability limit, the listing bounds and the simultaneous quantifiers\\
\bottomrule
\end{tabular}
\end{center}

\noindent What Lean does \emph{not} cover. In Part~I: the proof of the midpoint corollary from the criterion and the operation count. In Part~II: the written proof obtains the source functional from a published theorem on perfect matching, which is an external dependency; the Lean proof uses a different source. In Part~III: the uniform range of Proposition~\ref{M:prop:uniform} and the passage to the intersection of convex hulls. In Part~IV the Lean construction truncates differently from the text, as explained there. A machine-checked statement is only as good as its formulation; the statements are printed in full in the ancillary record \texttt{lean\_statements.txt}. These are machine checks run on one machine. They are not a third-party review.

\lead{Use of AI tools} The author directed the research, chose the questions, requested and reviewed revisions, and takes responsibility for the content. Proof ideas, constructions, program code, exact checks, the Lean development and drafts were produced in interaction with OpenAI ChatGPT and Codex. Anthropic's Claude and Google's Gemini contributed mathematical ideas and checked arguments. Claude was also used to compile and replay the Lean development independently, to write the independent checks of Appendix~\ref{app:checks}, and to prepare the exposition of this consolidated version. AI-assisted readings and checks are not independent peer review. Final author review of this version is pending.


\begin{thebibliography}{99}
\small
\bibitem{AH} A. Atserias and T. Hakoniemi. \refurl{https://doi.org/10.4230/LIPIcs.CCC.2019.24}{Size-degree trade-offs for sums-of-squares and Positivstellensatz proofs}. CCC 2019, LIPIcs 137, Article 24.

\bibitem{AR} P. Austrin and K. Risse. \refurl{https://arxiv.org/abs/2201.10835}{Perfect matching in random graphs is as hard as Tseitin}. arXiv:2201.10835, Appendix A.

\bibitem{stab} P. Beame, N. Fleming, R. Impagliazzo, A. Kolokolova, D. Pankratov, T. Pitassi and R. Robere. \refurl{https://doi.org/10.4230/LIPIcs.ITCS.2018.10}{Stabbing planes}. ITCS 2018, LIPIcs 94.

\bibitem{BCP} C. Borgs, J. Chayes and B. Pittel. \refurl{https://doi.org/10.1002/rsa.10004}{Phase transition and finite-size scaling for the integer partitioning problem}. Random Structures \& Algorithms 19 (2001), 247--288.

\bibitem{FHL} Y. Filmus, P. Hrube\v{s} and M. Lauria. \refurl{https://doi.org/10.4230/LIPIcs.STACS.2016.35}{Semantic versus syntactic cutting planes}. STACS 2016, LIPIcs 47.

\bibitem{FM} Y. Filmus and E. Mossel. \refurl{https://arxiv.org/abs/1507.02713}{Harmonicity and invariance on slices of the Boolean cube}. arXiv:1507.02713, 2015.

\bibitem{GaP} K. Gatermann and P. A. Parrilo. \refurl{https://arxiv.org/abs/math/0211450}{Symmetry groups, semidefinite programs, and sums of squares}. arXiv:math/0211450, 2002.

\bibitem{GP} M. Gl\"aser and M. E. Pfetsch. \refurl{https://doi.org/10.1137/1.9781611977912.132}{Sub-exponential lower bounds for branch-and-bound with general disjunctions via interpolation}. SODA 2024.

\bibitem{G} D. Grigoriev. \refurl{https://logic.pdmi.ras.ru/~grigorev/pub/square_knapsack_journal.pdf}{Complexity of Positivstellensatz proofs for the knapsack}. Computational Complexity 10 (2001), 139--154.

\bibitem{K1} D. Kostadinov. Four results on proof degree and additive structure in Subset Sum. Manuscript, December 2026.

\bibitem{K2} D. Kostadinov. Four results on sum-of-squares refutations of a single Boolean equality. Manuscript, December 2026. Its Part~I contains the outer-layer theorem.

\bibitem{KOS} P. K. Kothari, R. O'Donnell and T. Schramm. \refurl{https://doi.org/10.4230/LIPIcs.ITCS.2019.49}{SOS lower bounds with hard constraints: think global, act local}. ITCS 2019, LIPIcs 124, Article 49.

\bibitem{LP} T. Lee, A. Prakash, R. de Wolf and H. Yuen. \refurl{https://doi.org/10.4230/LIPIcs.CCC.2016.17}{On the sum-of-squares degree of symmetric quadratic functions}. CCC 2016, LIPIcs 50, Article 17.

\bibitem{PT} G. Pataki and M. Tural. \refurl{https://arxiv.org/abs/0808.0023}{Branching proofs of infeasibility in low density subset sum problems}. arXiv:0808.0023, 2008.

\bibitem{Pot} A. Potechin. \refurl{https://doi.org/10.4230/LIPIcs.ITCS.2019.61}{Sum of squares lower bounds from symmetry and a good story}. ITCS 2019, LIPIcs 124, Article 61.

\bibitem{Schoen} G. Schoenebeck. \refurl{https://schoeneb.people.si.umich.edu/papers/LasserreNew.pdf}{Linear level Lasserre lower bounds for certain \(k\)-CSPs}. FOCS 2008.
\end{thebibliography}
\end{document}